\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern,mathtools,amssymb,amsthm,booktabs}
\usepackage[top=27mm,bottom=28mm,left=28mm,right=28mm,headheight=14pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{RGB}{17,62,94}
\definecolor{link}{RGB}{11,83,103}
\usepackage[colorlinks,linkcolor=ink,citecolor=link,urlcolor=link,
            bookmarksnumbered=true,bookmarksopen=false,pdfdisplaydoctitle=true]{hyperref}
\usepackage{bookmark}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\,\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}

\newcommand{\PP}{\mathbb P}
\DeclareMathOperator{\Gal}{Gal}

\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\AGL}{AGL}

\DeclareMathOperator{\charac}{char}
\newcommand{\shorttitle}{Bicliques on arbitrary vertex subsets}
\hypersetup{pdftitle={Zarankiewicz bounds on arbitrary vertex subsets of definable graphs over finite fields},
  pdfauthor={Bernardo Quintero},pdfsubject={Extremal graph theory over finite fields},
  pdfkeywords={Zarankiewicz problem, definable graphs, finite fields, regularity, bicliques}}
\title{\bfseries Zarankiewicz bounds on arbitrary vertex subsets\\ of definable graphs over finite fields}
\author{\href{https://orcid.org/0009-0001-4667-150X}{Bernardo Quintero}}
\date{28 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Can one obtain an extremal graph by defining incidence over a finite
field and choosing the vertices by hand? We prove a power saving
over the classical Zarankiewicz bound on arbitrary subsets of two
definable vertex sets of size $O(q^s)$, for each fixed first-order
incidence rule. For example, in dimension four a $K_{4,4}$-free
choice spans $O(q^{7-1/4})$ edges. The general result applies to
$K_{s,t}$ for $4\le s\le t\le 2s-4$ and gives a linear packing
above the threshold. The proof uses walks between complete
bipartite configurations. We show that their endpoints move
independently and prove a square-root estimate for the resulting
sparse incidence operators.
\end{abstract}

\section{Introduction}\label{sec:intro}

Suppose that two points of $\F_q^4$ are joined when their coordinates
satisfy a polynomial equation of bounded degree. We may choose the
coefficients separately over every field. We may also discard as many
vertices as we wish, by any rule. Can the graph left on the two sets
avoid $K_{4,4}$ and still have order $q^7$ edges?

If the vertex sets themselves are given by fixed first-order formulas,
the sharp upper bound is of order $q^6$~\cite{Definable}. One reason
for the drop is that a definable set cannot have size strictly between
two consecutive integer powers of $q$, up to constant factors. This
last step is lost as soon as the vertices can be chosen freely. Even
the rational bicliques forced by the incidence geometry could in
principle concentrate on vertices that we choose to discard.

We prove that a power saving survives in every characteristic.
We can even join two vertices if a prescribed system with auxiliary
variables has a solution in the ground field.

\subsection{Statement}

Fix integers $s,t$ and a real constant $C>0$ with
\begin{equation}\label{eq:range}
       s\ge4,\qquad s\le t\le 2s-4 .
\end{equation}
Over $\F_q$, let $V,W$ and $E\subseteq V\times W$ be given by
fixed first-order formulas in the language of rings. All tuple
lengths are fixed. The formulas may have a fixed number of scalar
parameters with arbitrary values in $\F_q$. Assume that both
vertex sets have size at most $Cq^s$. A copy of $K_{s,t}$ may have
its $s$ vertices on either side. Write $e(A,B)=|E\cap(A\times B)|$.

\begin{theorem}\label{thm:main}
There are constants $L,c>0$ depending only on the fixed data
such that any $A\subseteq V$ and $B\subseteq W$ with
\[
                    e(A,B)\ge Lq^{2s-1-2/(s+t)}
\]
span at least $c\,e(A,B)$ pairwise edge-disjoint copies of $K_{s,t}$.
\end{theorem}

\begin{corollary}\label{cor:power}
If $A,B$ span no $K_{s,t}$ in either orientation, then
$e(A,B)=O(q^{2s-1-2/(s+t)})$. For $n=q^s$ the exponent in $n$ is
$2-1/s-2/(s(s+t))$. In particular it is $27/16$ for $K_{4,4}$.
\end{corollary}

Here $n$ measures the ambient scale. A version for ordinary graphs
is given in Section~\ref{sec:finish}. Examples in~\cite[Section~2]{Definable}
already give $\gg q^{2s-2}$ edges without $K_{s,s}$. The correct
exponent for arbitrary subsets lies between these two bounds.
Dimension three is different. The projective norm graph
of~\cite{ARS} gives a definable $K_{3,3}$-free example with
$\gg q^5$ edges. One can express the quadratic extension in a
basis and take a bipartite double cover of the loopless graph.

\subsection{The field scale and earlier work}

The bound of K\H ov\'ari, S\'os and Tur\'an~\cite{KST} has order
$q^{2s-1}$ at the ambient scale. For Boolean combinations of
polynomial equations on arbitrary point sets in equal dimensions
$s$, the estimate of Milojevi\'c, Sudakov and
Tomon~\cite[Theorem~1.3]{MST} gives the same order here. It applies
over general fields and takes the actual sizes of the two point sets
into account. They give matching constructions for balanced forbidden
bicliques when the forbidden part size is at least the sum of
the two dimensions. The comparison here uses $K_{s,s}$. For $t>s$,
excluding $K_{s,t}$ also excludes $K_{t,t}$. For a planar result
over prime fields see~\cite{Le}.

For example, if both chosen sets have size comparable to
$q^{s-\delta}$, our bound improves the exponent of $q$ in the
classical estimate provided
\[
                        \delta<\frac{2s}{(s+t)(2s-1)} .
\]
For $s=t=4$ this condition reads $\delta<1/7$.
We give no uniform improvement in the vertex count alone when
the field may grow arbitrarily fast. The edges between chosen
vertices are prescribed. If each selected vertex carries an
additional parameter of its own, that parameter must be included
in the ambient vertex budget.

A different power saving for algebraic relations was obtained by
Tartarotti~\cite[Theorem~1]{Tartarotti} over function fields with
finite residue field. There the exponent saving is uniform in
the residue field size, but the implied constant may depend on
that size. We require a bound uniform in $q$ for the ground fields
$\F_q$ themselves.

\subsection{Why walks of grids enter the proof}

Here is the difficulty already for $K_{4,4}$. Suppose the incidence
has about $q^7$ edges. Even a square-root discrepancy bound on the
full product allows an error of order $q^{8-1/2}$, larger than the
count we seek to control. And the four columns of a complete grid
may each be confined to a finite set as soon as we fix its four
rows. Treating the columns as independent random choices would
lose this dependence.

Consider instead one incident pair in a grid. Hold fixed the other
three rows and the other three columns. The chosen row can move
along the curve cut out by those three columns, and the chosen
column moves with it. Now change the six fixed vertices and
repeat. We prove that after boundedly many steps the initial and
final pairs can vary independently in the algebraic sense. For
larger $s$ we move a star of several incident pairs together.

The analytic counterpart is Theorem~\ref{thm:walk}. It gives a
square-root saving in the normalised incidence operator when one
fixed walk matrix has entries bounded by a constant times the
reciprocal of the ambient number of starting vertices. The
estimate holds after centring on a bounded definable partition.
Its dense case is closely related to the square-root regularity
theorem of Alswek~\cite{Alswek}, following the algebraic regularity
results of Tao~\cite{Tao} and Pillay and Starchenko~\cite{PS}.
We give a proof of the sparse estimate, adapting Alswek's
extension-field and long-walk argument. The input in our proof is
the earlier discrepancy estimate of~\cite{PS} together with
finite covers and the point-count estimates specified in the
appendix. A related norm estimate in~\cite[Section~2]{Spectral}
uses a smoothness condition on a projective incidence. Here the
walk hypothesis allows first-order restrictions on the edges.

To explain the exponent, let $\rho$ and $\sigma$ be the two
vertex densities on suitable cells of the final partition.
The main term in the normalised grid count is of order
$\Delta=\rho^s\sigma^t$. We retain both densities in a
Cauchy--Schwarz estimate so that the error is
$O(\sqrt{\Delta/q}+1/q)$. If the chosen edges number
$a q^{2s-1}$, we can arrange $\rho\sigma\asymp a$ and orient
the grid so that $\rho\ll\sigma$. Thus $\Delta\gg a^{(s+t)/2}$.
This explains why the argument succeeds when $q a^{(s+t)/2}$
tends to infinity.

Section~\ref{sec:prelim} states the spectral estimate, proved in
Appendix~\ref{sec:sqrt}, and finds the two vertex supports.
Section~\ref{thin:section} recovers the geometry of~\cite{Definable}
from a surviving graph whose density may tend to zero.
Section~\ref{sec:grids} chooses the grids with legitimate rational
labels. Sections~\ref{residual:section} and~\ref{sec:motion}
establish the geometric walk criterion. Section~\ref{sec:count}
counts the grids on our subsets, even with one edge prescribed
to lie in a small deletion set. Section~\ref{sec:finish} deduces
the packing theorem and its ordinary graph version.

\section{Counting tools and the two vertex supports}\label{sec:prelim}

\subsection{Uniformity}

All the finite fields in a limiting argument will have orders tending
to infinity. Our algebraic arguments use a nonprincipal ultraproduct
$F$ of these fields, with algebraic closure $\overline F$.
We follow~\cite[Section~3]{Definable}. A fixed finite presentation
over $F$ is read in the factors by choosing representatives for its
coefficients. After restricting to a set in the ultrafilter, open
conditions and the geometric properties used below persist in these
presentations. We use limits and large-order estimates along the
same ultrafilter. In particular, a bounded number of choices of
bounded-complexity formulas reduces to fixed formulas with parameters.
No formula is required for the chosen vertex subsets.

The uniform counting theorem
of Chatzidakis, van den Dries and Macintyre~\cite[Theorem~3.7 and Proposition~3.8]{CDM}
gives a finite list of possibilities for the sizes of nonempty
definable fibres,
\[
                    b q^d+O(q^{d-1/2}),
\]
with $d$ a nonnegative integer and $b>0$ rational. The alternatives
are definable in the parameters. We use Lang--Weil~\cite{LangWeil1954}
on fixed geometric families, with $b=1$ for a geometrically integral
$d$-fold. A proper closed locus on such a variety costs $O(q^{d-1})$
points. This last estimate also holds for the union of a bounded
number of conjugate proper loci.

Whenever we call a partition bounded and definable, both its
number of cells and their defining complexities are bounded. The
bounds can depend on our original formulas and fixed numerical
data, but are uniform in the field, its characteristic and the
values of parameters.

\subsection{A spectral estimate for sparse incidences}

A density error of order $q^{-1/2}$ would hide a relation of
density $q^{-1}$. We need the square-root saving \emph{relative to
the incidence count}. We give a sufficient condition in terms of
walks of fixed length. The proof is in Appendix~\ref{sec:sqrt}.

Let $U,V$ be definable sets of sizes $O(q^d),O(q^e)$ and let
$E(v,u)$ be a bounded nonnegative integer multiplicity with
definable level sets. We picture $E$ as an incidence with
$O(q^N)$ edges counted with multiplicity. We assume
\begin{equation}\label{eq:degrees}
 \sum_v E(v,u)\ll q^{N-d},\qquad
 \sum_u E(v,u)\ll q^{N-e},\qquad N\ge\max(d,e),
\end{equation}
where the three dimensions are fixed positive integers.
Use measure $q^{-d}$ per point on $U$ and $q^{-e}$ on $V$.
Write $\int_U f=q^{-d}\sum_{u\in U}f(u)$, and similarly on $V$.
The operator and its two-step walk matrix are
\begin{equation}\label{eq:operator}
 \mathcal T f(v)=q^{e-N}\sum_u E(v,u)f(u),\qquad
 H=\mathcal T^*\mathcal T=q^{-b}E^{\mathsf T}E,\qquad b=2N-d-e .
\end{equation}
Indeed $q^{-N}\sum E(v,u)f(u)g(v)=\int_V g\,\mathcal T f$.
The row sums of the symmetric matrix $H$ are bounded, so
$\|\mathcal T\|_{2\to2}=O(1)$.

\begin{theorem}[A bounded power of the walk matrix]\label{thm:walk}
Suppose that for some fixed positive integer $l$,
\begin{equation}\label{eq:walk}
                    H^l(u,u')\ll q^{-d}\quad(u,u'\in U).
\end{equation}
After omitting a definable set of $O(q^{d-1})$ points of $U$,
there is a bounded definable partition of the remaining points
into cells of size $\asymp q^d$ such that
\begin{equation}\label{eq:mixing}
                  \|\mathcal T f\|_2\ll q^{-1/2}\|f\|_2
\end{equation}
for every function $f$ vanishing on the omitted set and summing
to zero on each cell. The constants are uniform for fixed complexity,
dimensions, $l$ and constants in the hypotheses.
\end{theorem}

Two features matter. We may impose further definable restrictions
on the edges before choosing the partition. The walk bound persists
by nonnegativity. After choosing the partition we may test with
arbitrary functions, even ones selected in light of that partition.

\begin{lemma}\label{lem:power}
It suffices that for some fixed positive integer $j$ one has
$H^j=D+R$, where $D,R$ are symmetric and nonnegative entrywise,
$D(u,u')\ll q^{-d}$ and the row sums of $R$ are $O(q^{-1})$.
\end{lemma}

\begin{proof}
Both $D$ and $R$ are bounded by $H^j$ entrywise and hence have
bounded row and column sums. Expand $(D+R)^d$. A term with a factor $D$ has entries $O(q^{-d})$
by the bounded row and column sums of the other factors. The same
bound holds for the row sums of $R^d$. This gives~\eqref{eq:walk}
with $l=jd$.
\end{proof}

Here are three applications, in increasing order of geometric
content.
\begin{enumerate}
\item A bounded multiplicity on the full product satisfies
\eqref{eq:walk} with $N=d+e$ and $l=1$. The same holds for a
multiplicity supported on an arbitrary definable subset of the
product.
\item If two points of $U$ have $O(q^{b-d})$ common neighbours
counted with multiplicities, then $H(u,u')\ll q^{-d}$.
We may allow $O(1)$ exceptional partners per point, provided
$N-e\ge1$. Indeed each exceptional entry is
$O(q^{-b}q^{N-d})=O(q^{e-N})$ by~\eqref{eq:degrees}. Taking the
entries above $Cq^{-d}$ for large $C$ as the exceptional set
preserves symmetry. Apply Lemma~\ref{lem:power} with $j=1$.
\item The next criterion replaces a count of common neighbours
by a dominance test. It works even when two general points have
no common neighbour.
\end{enumerate}

\begin{proposition}[A geometric walk criterion]\label{prop:paths}
Suppose $U,V$ consist of rational points of varieties $A,B$ of
dimensions $d,e$, possibly restricted to definable subsets and
equipped with boundedly many labels per point. Suppose $A$ is
geometrically integral. Let a variety $G$ of dimension $N$ map
to $A$ and $B$ with fibre dimensions at most $N-d$ and $N-e$.
Assume $E(v,u)$ is bounded by a constant times the number of
rational points of $G$ over the underlying pair. All presentations
and label maps have bounded complexity, and $E$ is as above.

Form the full space of walks with $j$ steps from $A$ back to $A$,
each step passing through $B$,
\[
        W_j=(G\times_B G)\times_A\cdots\times_A(G\times_B G).
\]
If $W_j$ is geometrically integral of dimension $d+jb$ and
dominates $A\times A$ by its endpoints, the conclusion of
Theorem~\ref{thm:walk} holds.
\end{proposition}

\begin{proof}
For uniformity we work along an arbitrary sequence as in
Section~\ref{sec:prelim}. The loci where a geometric fibre dimension
exceeds a prescribed bound are constructible in the given families
\cite[Section~37.30]{Stacks}. We take their closures over $F$.
The resulting fixed closed sets specialise with bounded complexity
and still contain the loci where these bounds fail. Thus a
sequence contradicting uniformity would also contradict the
argument below.

The two fibre bounds imply~\eqref{eq:degrees}. Every term of
$H^j(u,u')$ counts paths with factor $q^{-jb}$. An underlying
path in $W_j$ contributes with bounded multiplicity, since $j$
is fixed and each vertex has boundedly many labels.
Outside a symmetric proper closed locus $F_0\subset A^2$, the
endpoint fibres have dimension at most $jb-d$. Thus entries
there are $O(q^{-d})$.

The inverse image of $F_0$ in $W_j$ has dimension at most
$d+jb-1$. By fibre dimension for its map to the \emph{first}
endpoint, outside a proper closed subset of $A$ the fibres have
dimension at most $jb-1$. This gives exceptional row mass
$O(q^{-1})$ at each retained point. The second use of fibre
dimension is important here. A bound for the total exceptional
mass would give no such pointwise conclusion.

Remove the exceptional first endpoints, costing $O(q^{d-1})$
labels. By walk reversal and symmetry of $F_0$ this also deals
with the other endpoints. Powers of the new walk matrix are
bounded entrywise by restrictions of the original powers, since
we only lost walks. Splitting its $j$th power according to $F_0$
now gives the two matrices of Lemma~\ref{lem:power}.
\end{proof}

\begin{example}\label{ex:badwalk}
One dominant component would not suffice. On two copies of
$\F_q^2$ join $(x,y)$ to $(m,c)$ if $x=m$ or $y=mx+c$.
Two points with different abscissae determine a line, giving a
dominant component of $W_1$. Yet with $N=3$ the conclusion fails.

Indeed, after any allowed omissions, all but $O(1)$ vertical
fibres still have at least $q/2$ points. Take a nonzero function
constant on the retained part of each such fibre, zero elsewhere
and summing to zero on every cell. This requires only boundedly
many linear conditions. The operator of $x=m$ on this function
has norm at least $1/\sqrt2$ times its input norm. The line
operator on all mean-zero functions has norm at most $q^{-1/2}$,
since its unnormalised Gram matrix is $qI$ plus the all-ones
matrix minus the sum of the all-ones blocks on vertical fibres.
The intersection of the two relations is the permutation
$(x,y)\mapsto(x,y-x^2)$ and contributes norm $1/q$.
Thus the large norm persists.
\end{example}

\subsection{Where a counterexample could live}

Put $M=(s+t)/2$. Suppose the packing assertion fails. By taking
$L\to\infty$ and $c\to0$ we obtain a sequence with
$e=e(A,B)\gg q^{2s-1-1/M}$, the ratio tending to infinity, and
maximum packing size $o(e)$. Necessarily $q\to\infty$. Delete
all edges of a maximal packing. This leaves $(1-o(1))e$ edges, and now
any $s$ distinct vertices on either side have at most $t-1$
common neighbours. The star count gives $O(q^{2s-1})$ surviving
edges, so $e=O(q^{2s-1})$ even before deletion. Set
\begin{equation}\label{eq:a}
    a=\min(1,e/q^{2s-1}),\qquad a^M q\longrightarrow\infty,
              \qquad e\asymp a q^{2s-1}.
\end{equation}

Apply Theorem~\ref{thm:walk} on both sides of the original
relation, using $N=2s$ and taking both vertex dimensions to be $s$.
Omitted vertices support $O(q^{2s-2})$ surviving edges by the
star count with these vertices first. Thus one cell pair
$U_0,V_0$ carries $\gg aq^{2s-1}$ surviving edges. Write
$A'=A\cap U_0$, $B'=B\cap V_0$. Both sets have size $\gg aq^s$,
since counting $s$-sets in $A'$ and using convexity gives
$O(|A'|q^{s-1}+q^s)$ surviving edges, and one can interchange the
sides.

Replace the two indicators in turn by their averages on their
cells, keeping zero outside. Each difference sums to zero on all
cells of the relevant partition, and~\eqref{eq:mixing} gives
\[
 \frac{|A'||B'|}{|U_0||V_0|}\,e(U_0,V_0)
      =e(A',B')+O(q^{2s-1/2}).
\]
The size bounds for $A',B'$ make the left coefficient
$\gg a^2$, and $e(A',B')\le e$.
Since $qa^4\to\infty$, the full relation on this pair has
$o(q^{2s})$ edges. Definable counting improves this to
$O(q^{2s-1})$. We henceforth use just this pair and fix the
ultraproduct of the resulting sequence.

\subsection{Recovering the two supports at the incidence scale}

\begin{lemma}\label{mix:support}
Let $s\ge4$ and let $\Gamma$ be a definable relation on two definable label sets
$\widetilde P,\widetilde X$ of sizes $O(q^s)$, with all degrees
$O(q^{s-1})$. On either side, each label has $O(q^{s-2})$ common
neighbours with every other label except for $O(1)$ partners.
Suppose two arbitrary vertex subsets span $O(aq^{2s-1})$ edges
of $\Gamma$, of which $\gg aq^{2s-1}$ have been retained. If
$0<a\le1$ and $a\sqrt q\to\infty$, there are subsets of the chosen
vertices of sizes $O(\lambda q^s)$ and $O(\mu q^s)$ carrying
$\gg aq^{2s-1}$ retained edges, where
\[
              0<\lambda,\mu\le1,\qquad\lambda\mu\asymp a .
\]
\end{lemma}

\begin{proof}
Now take $N=2s-1$ with both vertex dimensions $s$. The
common-neighbour test after Lemma~\ref{lem:power} applies in
each orientation, since $b-s=s-2$. Omitted vertices cost
$O(q^{2s-2})$ edges by the degree bound. Choose a cell pair
carrying $\gg aq^{2s-1}$ retained edges and let $\lambda,\mu$
be the proportions of chosen vertices in the two cells.
Replacing the indicators by their averages as before, the
number of edges of $\Gamma$ between the chosen vertices in
the two cells is
\[
     \lambda\mu\,|\Gamma\cap(\text{cell pair})|
                           +O(q^{2s-1-1/2}).
\]
Its order is $aq^{2s-1}$, and the error is negligible.
The full cell pair carries $\asymp q^{2s-1}$ edges by the
degree bound and definable counting, since $aq\to\infty$.
This proves the assertion.
\end{proof}

The upper bound \emph{before} deletion is what controls the
product of the two support sizes. The retained edges within
these supports can be chosen arbitrarily.

\section{Geometry supported by a thin surviving graph}
\label{thin:section}

The surviving graph determines the geometry even when its density tends
to zero. It does not determine which geometric grids have legitimate
rational labels. We keep these two issues separate. This section transfers
the geometric arguments of \cite{Definable} to the sparse setting and
selects the lists of solutions that will be used subsequently.

Throughout this section, $s\ge4$, $0<a\le1$, and
\begin{equation}\label{thin:density}
                         a^s q\longrightarrow\infty.
\end{equation}
All constants are independent of $a$. Limits and generic constructions
are taken along the fixed ultrafilter. In particular, every algebraic
family and every open used below has fixed complexity in the finite
factors. The arbitrary surviving edges are used only in counts.

\subsection{The terminal model and its supports}

Here is the geometric output needed later. Independence of $h$ solutions
means that their underlying vertices are jointly general in the $h$-fold
product, or equivalently that their coordinates have transcendence degree
$hs$ over $\overline F$.

\begin{proposition}\label{thin:geometry}
Assume~\eqref{thin:density}. In a fixed definable relation with
$O(q^s)$ vertices per part and $O(q^{2s-1})$ edges, let two arbitrary
vertex subsets span $O(aq^{2s-1})$ edges. Suppose that a subgraph
on these subsets retains $\gg aq^{2s-1}$ edges and that every $s$
distinct vertices on either side have at most $B_0$ common surviving
neighbours, for fixed $B_0$.

After bounded changes of model and restrictions to opens, the bilateral
model of \cite[Theorem~3.2]{Definable} exists with
$\gg aq^{2s-1}$ surviving labelled edges. Its underlying incidence
$I\subset P\times X$ has smooth geometrically integral $s$-dimensional
vertex spaces, smooth geometrically integral neighbourhoods, and distinct neighbourhood
closures for every pair of distinct vertices on the chosen opens.
For $1\le h<s$, the common-neighbour variety of $h$ general vertices
is geometrically integral of dimension $s-h$. The covers of common
neighbours of $s$ general vertices are finite \'etale on opens, with
\[
                         D_P,D_X\ge2s-2.
\]
There are subsets of the legitimate row and column label supports of sizes
$O(\lambda q^s)$ and $O(\mu q^s)$ spanning $O(aq^{2s-1})$
legitimate edges and retaining $\gg aq^{2s-1}$ surviving edges,
with $0<\lambda,\mu\le1$ and $\lambda\mu\asymp a$.
The model and the support bounds allow us to interchange rows and
columns.
In both orientations an independent $s$-tuple of solutions exists,
and every shorter independent list extends to such a tuple.
The geometric permutation actions are exactly among the possibilities
in \cite[Theorem~16.1]{Definable}. In particular, for $s\ge7$ they
contain the natural alternating groups, and every $s$ distinct solutions
are independent.
\end{proposition}

The pair at the end of Section~\ref{sec:prelim} satisfies these
hypotheses by~\eqref{eq:a}, since $M\ge s$.

We prove the proposition in stages, specifying every density-dependent
step of the transfer. The finite certificate decomposition of
\cite[Lemma~3.1]{Definable} has a piece carrying
$\gg aq^{2s-1}$ surviving edges. Its support has dimension $2s-1$,
since a smaller support has only $O(q^{2s-2})$ points. Both projection
closures have dimension $s$. The vertex budget bounds them above, and
if one had dimension at most $s-1$, the star bound with that side first
would give only $O(q^{2s-2}+q^s)$ surviving edges. These losses are
negligible because $aq\to\infty$. The separation of vertex fields
and the radicial reduction in \cite[Section~3.3]{Definable} cost
only the same lower-dimensional losses.

The divisor-parameter step of \cite[Section~3.4]{Definable} requires
an estimate retaining all surviving degrees. Write $d_p$ for these
degrees. As in that construction we work on the fixed full-degree opens.
If the parameter image had dimension at most $s-1$, it would
have $O(q^{s-1})$ rational values. For each such value $u$, all full
neighbours of labels with parameter $u$ lie in a common set $V_u$ of
size $O(q^{s-1})$. The surviving common-neighbour bound gives
\[
 \sum_{p:\,u(p)=u}\binom{d_p}{s}
             \le C\binom{|V_u|}{s}\ll q^{s(s-1)}.
\]
Bounded label multiplicities are included in $C$. Since
$d^s\ll_s\binom d s+1$ for nonnegative integers $d$, summing over
parameters and applying H\"older yields
\[
 a^s q^{s^2}
 \ll \frac{(\sum_p d_p)^s}{O(q^s)^{s-1}}
 \le \sum_p d_p^s
 \ll q^{s^2-1}+q^s.
\]
This contradicts~\eqref{thin:density}. Thus the parameter image has
dimension $s$, and the parameter maps are generically finite. The
separability test and the bilateral degree-drop construction of \cite[Sections~3.4--4]{Definable} are
geometric and now apply unchanged. At each matched-cover step, average
the finitely many twists over the surviving edges. One twist preserves
a constant fraction. Each proper closed edge locus costs
$O(q^{2s-2})$, so the finite sequence of steps preserves the required
order of magnitude.

Keep the full legitimate labelled relation, its maps to the original
vertices, and the bounded multiplicities. The local injectivity from
\cite[Theorem~3.2]{Definable} says that distinct neighbours at a fixed
label have distinct original projections. Thus both surviving
common-neighbour bounds persist. Pull back the two vertex subsets
to labels. They span $O(aq^{2s-1})$ legitimate edges by bounded
multiplicity over original edges. Two labels over distinct points
of the model $P$ or $X$ have $O(q^{s-2})$ common neighbours, since the two distinct
integral neighbourhood closures meet in dimension at most $s-2$.
Each label has only $O(1)$ partners over the same model point. Full degrees are $O(q^{s-1})$. Thus Lemma~\ref{mix:support}
applies on this model. It supplies supports of sizes $O(\lambda q^s)$ and
$O(\mu q^s)$ carrying $\gg aq^{2s-1}$ surviving edges, where
\begin{equation}\label{thin:supports}
              0<\lambda,\mu\le1,\qquad \lambda\mu\asymp a.
\end{equation}
The full cell pair in the proof of that lemma has
$\asymp q^{2s-1}$ legitimate edges, so the construction of the row
cover and edge certificates in \cite[Section~5]{Definable} applies
at full density.
Choose independently one label over each point of $P$ or $X$ in
the support. Every
surviving edge has a uniformly positive probability of being preserved.
A suitable choice gives an unlabelled graph $H\subset I(\F_q)$ with
the same order of edges and the same support bounds. Trim vertices of
current degree below $ca q^{s-1}$, for a sufficiently small fixed
$c>0$. The total cost is $O(caq^{2s-1})$. This preserves the support
bounds and leaves every nonisolated vertex with degree at least
$ca q^{s-1}$.

\subsection{General configurations from small supports}

Completing $h$ distinct columns to $s$ at each common retained row,
then applying the common-neighbour bound, gives
\begin{equation}\label{thin:codegree}
 |N_H(x_1,\ldots,x_h)|
                 \ll a^{-(s-h)}q^{s-h}\qquad(1\le h\le s).
\end{equation}
The same estimate holds in the other orientation. In particular, a
fixed family of ordered $h$-tuples of distinct columns of dimension
at most $(h-1)s$ accounts for at most
\begin{equation}\label{thin:dependent-stars}
                  O\bigl(a^{-(s-h)}q^{h(s-1)}\bigr)
\end{equation}
retained one-row stars.

For general-position rectangles, using \eqref{thin:codegree} on a bad
column locus would lose unnecessary powers of $a$. Instead remove that
locus before choosing the other rows. Fix $h<s$ and a dense open in
$X^h$. The one-row incidence with $h$ columns is integral of dimension
$s+h(s-1)$ and dominates $X^h$, as in the proof of
\cite[Theorem~6.2]{Definable}. Hence stars outside this open number
$O(q^{s+h(s-1)-1})$ in the full incidence.

Convexity over the row support, whose size is $O(\lambda q^s)$,
gives at least
\[
             c_1\lambda\mu^h q^{s+h(s-1)}
\]
ordered retained stars with distinct columns. Here and below the fixed
positive constants can decrease. The contribution of bounded degrees
is negligible, since the mean row degree is at least a constant times
$\mu q^{s-1}\to\infty$. The exceptional stars are negligible too,
because $\lambda\mu^h\gg a^h$ and $a^h q\to\infty$.
At most $O((\mu q^s)^h)$ ordered tuples lie on the column
support. Thus the mean number of rows above the remaining tuples
is at least a constant times $\lambda q^{s-h}$, which tends to infinity.
A second application of convexity supplies
\begin{equation}\label{thin:rectangles}
       \gg\lambda^s\mu^h q^{s^2}\gg a^s q^{s^2}
\end{equation}
ordered $K_{s,h}$ with columns in the prescribed open. A proper closed
subset of the row product contributes only $O(q^{s^2-1})$ such
rectangles, since each $s$-tuple of distinct rows has boundedly many
common columns. Thus we may impose any fixed dense opens on both
products, since $a^s q\to\infty$. Interchanging $\lambda$ and $\mu$
proves the reverse assertion.

The geometric argument of \cite[Theorem~6.2]{Definable} gives
integral proper intersections. The counts above then allow us to
apply the argument of \cite[Lemma~6.4]{Definable} to obtain a unique
orbit of independent $h$-tuples for every $h<s$. Over such a tuple the input
rows vary independently on its common-neighbour variety, giving a
regular function-field extension. Any further solution is either
algebraic over the tuple or contributes exactly $s$ new parameters.
No rational orbit count is being transferred here.

\subsection{The degree bound}

We call a column \emph{useful} when it has retained degree
$\gg aq^{s-1}$ on the opens currently in use. After any fixed
restriction costing $O(q^{2s-2})$ edges we can choose
$\gg aq^s$ useful columns again. Indeed, the remaining edge count
is $\gg aq^{2s-1}$, there are $O(q^s)$ columns, and each has
degree $O(q^{s-1})$.

First suppose that the mixed divisor class vanishes. The rigidity and
descent statements of \cite[Lemmas~8.1--8.2]{Definable} give a product
equation on fixed affine opens. Write it as a shortest sum
\[
                         f(p,x)=\sum_{i=1}^R b_i(p)c_i(x).
\]
The two projective images are nondegenerate $s$-folds. Separation of
neighbourhoods and the \'etale solution maps make the parameter maps
birational and separable, as in \cite[Theorem~7.4]{Definable}. Restrict
to fixed opens where they are isomorphisms. This costs only
$O(q^{2s-2})$ retained edges.

Put $k=\lfloor s/2\rfloor$ and $\epsilon=s-2k$. Proposition~7.2 of
\cite{Definable} applies directly with $d=s$ and arbitrary retained
row degrees $d_p$. If $R\le ks+\epsilon$, it gives
$\sum_p d_p^s\ll q^{s^2-1}$. On the other hand, H\"older and the
$O(q^s)$ row budget give
\[
          \sum_p d_p^s
          \ge \frac{\bigl(\sum_p d_p\bigr)^s}
                         {O(q^s)^{s-1}}
          \gg a^s q^{s^2}.
\]
This contradicts $a^s q\to\infty$. Consequently
\begin{equation}\label{thin:rank}
                       R\ge ks+\epsilon+1\ge2s+1.
\end{equation}
In particular no additional equal-sum argument is needed.

The span and degree arguments of \cite[Section~7.3]{Definable} use
only the proper intersections already proved. They give
$D_X=\deg Y_X$, a vector span of dimension $R-s$ for the final
solution set, and independence of every linearly independent list of
at most $s$ solutions. Thus an independent $s$-tuple exists, and
$D_X\ge R-s$. The same holds in the opposite orientation.
For $s\ge6$, \eqref{thin:rank} already gives $D_X,D_P\ge2s-2$.

For $s=4,5$ the two lower bounds from rank are respectively $5$ and
$7$, one below what is required. Equality would give a projective
variety of minimal degree, a rational normal scroll, possibly a cone.
We use the classification and ground-field descent exactly as in
\cite[Section~7.3, proof of Theorem~7.4]{Definable}. The degree is at
least five, so neither the Veronese exception nor the rank-four
quadric exception occurs. After spreading and using a rational smooth
point, the ruling is defined over the ground field. Its rational
points lie on $O(q)$ rational ruling $(s-1)$-planes, together with the
possible vertex of dimension at most $s-2$.

Here the small-subspace estimate must retain its density parameter.
For useful columns in any vector subspace of dimension at most $s$,
\cite[Lemma~7.1]{Definable} gives
\[
                  avq^{s-1}\ll vq^{s-1-1/s}+q^s,
\]
where $v$ counts the column vertices. By~\eqref{thin:density}, $aq^{1/s}\to\infty$.
Thus $v=O(q/a)$, an estimate valid for all $s\ge4$. The ruling and vertex together contain only
$O(q^2/a)$ useful columns. There are $\gg aq^s$ useful columns,
contradicting $a^2q^{s-2}\to\infty$. This excludes equality and proves
the required bounds also for $s=4,5$.

Now suppose the mixed divisor class is nonzero. The existence of an
independent $s$-tuple follows from the trace argument in
\cite[Lemma~8.5]{Definable}. Its only counting input is the independent
$(s-1)$-tuple and the proper-cut conclusion already established. For
clarity, if no independent extension exists, all solutions are
algebraic over those $s-1$ columns. Their Albanese sum is a symmetric
rational function of the input rows. Rigidity writes it as a constant
plus the sum of one rational map on each row. Regularity over the
column field makes this sum constant on the product of common row
curves, hence constant on the full row space. The detection argument
of \cite[Lemma~8.3]{Definable} then forces the mixed class to vanish,
reducing to the product case just proved. The polarization argument
used for detection permits inseparable isogenies, so this step imposes
no characteristic restriction.

We detail the other place where density enters the mixed case. To bound
$D_P$, write $\tau$ for the dimension of the column class image and put
$d=s-\tau$. Fix the affine target in $P$ over $F$ first. If $d\ge2$,
restrict the class image to the open of fibres of dimension $d$, then
choose a fibre carrying $\gg aq^d$ useful columns. Such a fibre exists
because there are $\gg aq^s$ useful columns and $O(q^\tau)$ possible
class values. A component carrying this order has dimension $d$ and
descends to $F$. Otherwise its rational points lie in an intersection
with a distinct conjugate, containing only $O(q^{d-1})$ points.
The same comparison allows restriction to any fixed dense open of that
component, since $aq\to\infty$.

As in \cite[Lemma~9.2]{Definable}, trivialise the bundle on this class
fibre without subsequently shrinking the fixed target. Its sections
have an $F$-defined span of dimension $R_0$. The small-subspace estimate
just proved bounds by $O(q/a)$ the useful columns represented in each
vector subspace of dimension at most $s$, with repetitions counted.
First $R_0>s$, since otherwise $aq^d\ll q/a$. Averaging over the
$s$-dimensional subspaces gives
\[
           aq^d\frac{q^s-1}{q^{R_0}-1}\ll q/a,
                 \qquad a^2q^d\ll q^{R_0-s+1}.
\]
Since $a^2q\to\infty$ and dimensions are integers,
$R_0\ge s+d-1$.

The remaining arguments are geometric. The common row curve has genus
$g\ge\tau$ by \cite[Lemma~8.4]{Definable}. When $\tau\ge s-1$,
\cite[Lemma~10.1]{Definable} supplies a degree-$D_P$ line bundle with
at least $s$ sections. Clifford's inequality in the special case and
Riemann--Roch otherwise give $D_P\ge2s-2$. When $d\ge2$,
\cite[Proposition~9.1]{Definable} injects the fixed-class span into a
degree-$D_P$ line bundle on the same curve. In the special case,
\[
                  s+d-1\le1+D_P/2,
\]
and in the nonspecial case,
\[
                  s+d-1\le D_P+1-g\le D_P+1-s+d.
\]
Both imply $D_P\ge2s-2$. Exchanging sides proves the bound for $D_X$.
These are the two cases of \cite[Theorem~10.2]{Definable}, with the
sparse class-fibre count supplied above.

\subsection{Collisions and permutation actions}

The group-theoretic and descent arguments of
\cite[Sections~16--20]{Definable} now have their geometric inputs.
Their only remaining uses of density are two collision counts. We
sum their errors over all rows before applying a density estimate.
Put $Q=q^{s-1}$, and restrict to a fixed row open on which the number
of full neighbours is between $cQ$ and $CQ$. Such an open exists by
geometric integrality and uniform Lang--Weil. Removing its complement
costs $O(q^{2s-2})$ edges, so the remaining retained degrees $d_p$
still satisfy $\sum_p d_p\gg aq^sQ$.

For the finitely many generic conditions used in each construction,
let $E_j(p)$ count the exceptional ordered $j$-tuples of full
neighbours on row $p$. Include all required reorderings and derived
identities in these conditions. The full-incidence exceptional-star
bounds give
\begin{equation}\label{thin:collision-errors}
             \sum_p E_j(p)\ll q^{s-1}Q^j\qquad(1\le j\le4).
\end{equation}
Repeated inputs may instead be charged separately. None of these
exception sets depends on the arbitrary retained graph.

In the affine case the descended operation is
$F(x,y,w)=x-y+w$ on the finite affine geometry of solution labels.
It is a singleton construction and gives a unique rational output
on the good rational inputs. The inverse
identities and the elimination identity are
\begin{equation}\label{thin:affine-identities}
 F(z,c,b)=a_0,\qquad F(b,a_0,z)=c,\qquad
 F(b,d,z)=F(a_0,d,c),\qquad z=F(a_0,b,c).
\end{equation}
On row $p$, average over the full neighbour $b$. We may choose $b$
so that the numbers $L_p,J_p$ of invalid remaining pairs and triples
satisfy, simultaneously,
\[
 L_p\ll E_3(p)/Q+Q,\qquad J_p\ll E_4(p)/Q+Q^2.
\]
The final terms allow repeated inputs. Simultaneous bounds follow by
averaging the sum of the two counts divided by their respective
averages, omitting any zero average. A valid pair includes the inverse
identities and the assertion that its output is a rational full
neighbour. There are at least $(d_p^2-L_p)_+$ valid retained pairs
$(a_0,c)$. For each output they form a matching by the inverse
identities. Cauchy--Schwarz over $O(Q)$ outputs therefore gives at
least $c(d_p^2-L_p)_+^2/Q$ collisions
\[
                       F(a_0,b,c)=F(d,b,e).
\]
Here $x_+=\max(x,0)$. The inequality
$(x-y)_+^2\ge x^2-2xy$ and $d_p\ll Q$ bound this below by
$c d_p^4/Q-CQL_p$. A triple $(a_0,c,d)$ determines a collision.
Repeated retained entries cost $O(Q^2)$ by the matching property,
and invalid remaining triples cost $O(J_p)$. Outside these exceptions,
\eqref{thin:affine-identities} gives $e=F(a_0,d,c)$. Thus the number
of distinct retained quadruples in the fixed family of dimension at
most $3s$ is at least
\begin{equation}\label{thin:affine-collisions}
       c d_p^4/Q-C\bigl(E_3(p)+E_4(p)/Q+Q^2\bigr).
\end{equation}
We retain this lower bound even when it is negative.

In the projective case use the descended lines and planes of
\cite[Sections~16.4 and~17.3]{Definable}. A linked pair means a pair
whose line has a third rational point. Outside the $E_1(p)$ exceptional
full neighbours, every endpoint has $\gg Q$ links in the full row.
Linkage is transitive on good triples. Include in $E_2(p)$ failures
of the following two geometric conditions. Every point of the
descended line is incident with the row, and any two of its points
determine that same line. Frobenius can permute the points on a
line. We need a rational third point only for a linked pair.
Include failures of the plane and transitivity conditions in $E_3(p)$.

The total number of links from retained endpoints to full neighbours
is at least $c d_pQ-CQE_1(p)$. Cauchy--Schwarz over the full middle
vertex gives at least
\[
             c d_p^2Q-C\bigl(Q^2E_1(p)+Q^2\bigr)
\]
two-link paths with distinct retained endpoints. Exceptional triples
cost $O(E_3(p))$, and endpoint pairs outside the pair open cost
$O(QE_2(p))$. Each endpoint pair has $O(Q)$ middle vertices.
Consequently there are at least
\[
 \bigl(c d_p^2-C[QE_1(p)+E_2(p)+E_3(p)/Q+Q]\bigr)_+
\]
good linked retained pairs. Choose one rational third point on each
pair line. Cauchy--Schwarz over $O(Q)$ choices gives collisions of two
pairs at their chosen third point. Applying the same positive-part
inequality as above, their number is at least
\[
 c d_p^4/Q-C\bigl(Q^2E_1(p)+QE_2(p)+E_3(p)+Q^2\bigr).
\]
The choice of third point may depend on the row. Nevertheless the first
three retained entries determine boundedly many fourth entries. The
first pair determines its chosen point, and the fourth entry lies on
the finite line through that point and the third entry. Thus removing
exceptional first triples costs only $O(E_3(p))$. On an admissible triple the third entry lies outside the first pair
line. Its line to the chosen point meets the first line only there.
Since that point is an extra point of each pair line, the four
entries are distinct. The derived-line identities put them in the
plane spanned by the first three. Repeated entries, if counted
before imposing these conditions, cost $O(Q^2)$. We obtain the same
lower bound, with adjusted constants, for distinct retained quadruples
in a fixed family of dimension at most $3s$.

In either construction, summing the rowwise bounds and using
\eqref{thin:collision-errors} gives at least
\[
 c\sum_p d_p^4/Q-C\bigl(q^{s-1}Q^3+q^sQ^2\bigr)
\]
retained quadruple stars in that family. H\"older over $O(q^s)$ rows
gives
\[
        \sum_p d_p^4/Q
        \ge \frac{(\sum_p d_p)^4}{O(q^s)^3Q}
        \gg a^4q^sQ^3.
\]
Since $Q\ge q$ and $a^4q\to\infty$, the error is negligible.
On the other hand, \eqref{thin:dependent-stars} at $h=4$ bounds
these stars by $O(a^{-(s-4)}q^{4s-4})$. The ratio of the lower
bound to this upper bound is $\gg a^s q\to\infty$.
This proves the contradictions needed in the group classification.
For $s=4$, the identities used here are valid on general one-row
quadruple stars without assuming a fifth independent solution. An
independent quadruple already has transcendence degree sixteen, equal
to the dimension of the integral one-row incidence with four columns.
Thus its incidence with one input row is general on that variety,
as in \cite[Section~17.1]{Definable}.

The remaining closure bounds, finite permutation classification and
comparison of position actions in the two orientations are unchanged.
In particular the projective-line elimination in
\cite[Section~20]{Definable} is applied in both directions before
excluding degree nine. This proves the group assertion of
Proposition~\ref{thin:geometry}. For $s\ge7$, its alternating action
is transitive on ordered distinct $s$-tuples, since
$D\ge2s-2\ge s+2$. The existence of one independent tuple therefore
makes every such tuple independent. In every dimension, a shorter
independent list can be carried to a prefix of an independent
$s$-tuple by uniqueness of the orbit in its length. Transport the
remaining entries back by the inverse permutation. This completes
the proof of Proposition~\ref{thin:geometry}.\hfill$\square$

\subsection{Selected lists and four independent outputs}

For $4\le s\le6$ choose the independent ordered $s$-tuples of solutions.
In the binary affine actions require in addition affine independence
in their binary vector space. We call these the \emph{selected lists}.
For $s\ge7$ every ordered list of distinct solutions is allowed.
Selection is invariant under permutations of the entries and under
arithmetic monodromy. Algebraic independence is invariant, and in the
binary cases the arithmetic normalizer preserves the affine structure.

For a selected list, fix $s-1$ of its entries as anchors. The residual
orbit containing the last entry has the following length $\ell$.
In a row with two lengths, discard an orbit lying in the algebraic
closure of the anchors.
\begin{equation}\label{thin:orbits}
\begin{array}{c|c|c}
 s&\text{geometric action}&\ell\\ \hline
 4,5,6&A_D,S_D&D-s+1\\
 4&\AGL_n(2),\ 2^4\rtimes A_7&D-4\\
 4&M_{11}\text{ on }11,\ M_{12},M_{23},M_{24}&D-3\\
 4&M_{11}\text{ on }12&3,6\\
 4&M_{22},\ M_{22}\rtimes C_2&3,16\\
 5&M_{12},M_{24}&D-4\\
 5&M_{23}&3,16\\
 6&M_{24}&3,16
\end{array}
\end{equation}
These are the pointwise-stabiliser data in
\cite[Sections~23.1 and~27.1]{Definable}. In the binary cases the
triple stabiliser fixes the fourth point of its affine plane and is
transitive outside that plane. For the full affine group this follows
by extending bases. In the exceptional action of degree sixteen the
triple stabiliser acts regularly on the twelve points outside the
plane. Every selected residual orbit therefore has length at least
three. This is a geometric statement made before any row-label base
change.

Four distinct outputs will normally be independent, including when
they do not form a selected list. The only exception has a precise
block structure.

\begin{lemma}\label{thin:quad}
In either orientation, every four distinct solutions are independent,
except possibly when $s=4$ and the action is $M_{22}$ or
$M_{22}\rtimes C_2$ in degree $22$. In that exception the closures of
triples may be blocks of a $3$-$(22,6,1)$ design. A quadruple is
independent exactly when its fourth entry lies outside the block of
the other three. The residual orbit of a selected list then consists
of the sixteen points outside its anchor block.
\end{lemma}

\begin{proof}
For $s\ge5$ all listed actions are transitive on ordered distinct
quadruples. One such quadruple is independent, as part of an independent
$s$-tuple, so all are. The same observation handles the four-transitive
actions in dimension four.

Suppose $s=4$. Every triple is independent by the argument of
\cite[Theorem~16.1 and Section~17]{Definable}, with the collision
estimates just proved. Let $h$ be the size of
its closure among the $D$ solutions. The closure is proper, since
an independent quadruple exists. Any triple contained in this closure
has the same closure, by equality of transcendence degrees.
Distinct closures therefore meet in at most two points. Fixing a pair
partitions the other $D-2$ points into sets of size $h-2$, whence
\begin{equation}\label{thin:blocks}
                              h-2\mid D-2.
\end{equation}
For $M_{11}$ on twelve points the residual suborbits have sizes three
and six. The possible proper closures have sizes $3,6,9$, and
\eqref{thin:blocks} leaves only $h=3$. In degree twenty-two the
corresponding possibilities are $3,6,19$. Divisibility excludes $19$.
If $h=6$, the closure blocks give the asserted design, since each
triple belongs to its unique closure block. The orbit of size three
lies inside the block and the orbit of size sixteen lies outside.
The extension dichotomy proved above identifies the latter precisely
with the independent extensions.

In a binary affine action the possible proper closures have sizes
$3,4,D-1$. Divisibility excludes $D-1$, since $D-3$ does not divide
$D-2$ for $D\ge8$. It remains to exclude $h=4$. In that case the
closure is the affine plane of the three points and its fourth point
is $F(a_0,b,c)=a_0+b+c$. This operation is invariant under the
arithmetic normalizer. The descent of
\cite[Sections~16.2 and~17.1]{Definable} applies to triples because
their common row curve is geometrically integral. Thus the fourth
point defines a singleton operation on general triples.

Take an independent quadruple of solutions. It is affinely independent
under the supposition $h=4$. The identities
\eqref{thin:affine-identities} hold, with addition equal to subtraction
in this binary label space. All triples involved are distinct and
therefore independent. The quadruple with one input row is general on
the one-row incidence of dimension sixteen, so those identities hold
on its dense open. The affine collision count above applies verbatim
with $Q=q^3$. It gives $\gg a^4q^{13}$ retained stars on a family of
quadruples of dimension at most twelve, whereas four distinct retained
columns have only $O(1)$ common rows. This contradicts
$a^4q\to\infty$. Therefore $h=3$ also in the binary cases, completing
the proof.
\end{proof}

All density comparisons above follow from~\eqref{thin:density}.
Besides $a^s q\to\infty$, the rectangle counts use $a^h q\to\infty$
for $h<s$, the collision errors use $a^4q\to\infty$, and the
small-subspace estimate uses $aq^{1/s}\to\infty$. The class-fibre
and scroll comparisons require only $aq\to\infty$,
$a^2q\to\infty$, and $a^2q^{s-2}\to\infty$.
The selected lists and the block exception are therefore fixed
geometrically at the stated density. Rational labels and the number
of legitimate grids on their components are addressed next.

\section{Choosing the grids}\label{sec:grids}

By Proposition~\ref{thin:geometry} we may work with the full
legitimate incidence $\Gamma$ on label sets
$\widetilde P\subset L_P(\F_q)$ and $\widetilde X\subset L_X(\F_q)$.
Here $L_P,L_X$ are the algebraic label varieties finite over $P,X$
on our opens. We orient the two supports of the proposition so
that $\lambda\le\mu$. This is why the theorem allows either
orientation of a biclique.

We always take the same number of columns, even when asking for
a smaller biclique. Write
\begin{equation}\label{eq:grid}
    T=2s-4,\qquad r=s-1,\qquad m=T-r=s-3,\qquad N=s^2 .
\end{equation}
A grid consists of $s$ ordered distinct rows and $T$ ordered
distinct common columns. Only the first $t$ columns will have to
belong to the chosen subset. Once the rows are fixed, all remaining
choices on our opens have bounded multiplicity. Thus the extra
columns cost no power of $q$. They give us more freedom to split
the grid, a point that will matter in dimension six.

\subsection{Ordered solution components}

Over the finite \'etale open of $P^s$ take the cover of ordered
$T$-lists of distinct common columns. Its geometric components
correspond to orbits on ordered lists for the common-column group
$G_X$ of degree $D_X$. Every such component has dimension $N$.
We select components by the following conditions on the list
over a geometric generic row tuple.
\begin{enumerate}
\item For $s=4$ take the selected lists of
Section~\ref{thin:section}, including affine independence in the
binary affine actions.
\item For $s\ge5$ in the natural alternating and symmetric actions
take all lists. There is only one orbit, since $T\le D_X-2$.
\item For the remaining actions use the following table.
\end{enumerate}
\begin{center}
\begin{tabular}{ccl}
\toprule
$s$ & $G_X$ & condition on the $T$ entries\\
\midrule
$5$ & $M_{12}$ & the six points do not form a hexad\\
$5$ & $M_{23}$ & no five lie in a heptad\\
$5$ & $M_{24}$ & none imposed\\
$6$ & $M_{24}$ & no seven lie in an octad\\
\bottomrule
\end{tabular}
\end{center}
The blocks in question belong to the Witt designs
$5$-$(12,6,1)$, $4$-$(23,7,1)$ and $5$-$(24,8,1)$, respectively.
We use the standard permutation models of
\cite[Sections~6, 7 and~9]{Cuypers} and
\cite[Sections~23--24]{Definable}. In particular, a heptad is
obtained by deleting the fixed letter of $M_{23}$ from an octad
containing it.

For $M_{23}$ choose four points and then a fifth outside their
unique heptad. Each of the five four-subsets of this set rules
out at most three external letters as the sixth. As $15<18$,
a choice remains. For $M_{24}$ in dimension six first choose
six points not contained in an octad, by taking the sixth
outside the octad of the first five. Each of their six five-subsets
forbids at most $\binom32$ external pairs, out of $\binom{18}2$
available. Any other pair gives a selected eight-set.
These are existence arguments on the underlying letters. We
make no assumption of transitivity on the ordered lists satisfying
a condition in the table.

The selection is arithmetically invariant. In dimension four this
follows as in Section~\ref{thin:section} and
\cite[Proposition~27.3]{Definable}. In the table the arithmetic
permutations normalise $G_X$, which is self-normalising in each
of these actions. Keep only geometric components defined over $F$.
Indeed, after spreading the disjoint decomposition on the finite
\'etale open and the permutation by Frobenius, a component moved by
Frobenius contributes no rational points.

\subsection{General sublists}

In either orientation every list of $r$ distinct solutions is
independent and the group is transitive on such lists, by
Proposition~\ref{thin:geometry} and the actions there.
We need one more criterion when $G_X=M_{23}$ at $s=5$ or
$G_X=M_{24}$ at $s=6$. An $s$-list outside every block of the
respective design is independent. In fact, the pointwise stabiliser
of $r$ entries has orbits of sizes $3$ and $16$ on the others,
the former completing their unique block. The closure of the
$r$ entries among the solutions has size $h$ with
\[
                          h-r+1\mid D_X-r+1=20.
\]
As in Lemma~\ref{thin:quad}, one obtains the divisibility by
fixing $r-1$ entries and partitioning the remaining letters by
closure. The closure is proper and cannot include just the
sixteen-point orbit in addition to its $r$ entries, since
$17\nmid20$. Hence every point outside the block gives an
independent extension. We do not need the converse.

In particular any $j\le r$ positions are jointly general in $X^j$.
Write $P_Y$ for the common row variety of $j$ such columns $Y$.
It is geometrically integral of dimension $s-j$ on the relevant
open. The projection of a selected grid to $Y$ and its $s$ rows
is dominant on the family of products $P_Y^s$. Indeed it is
generically finite onto its image, and
\[
                        js+s(s-j)=N .
\]
The family over general $Y$ has integral generic fibre, so there is
only one component dominating the $Y$-space. We can also read this
projection as forgetting entries of a finite \'etale list cover on
the row open.

We will use smoothness here even in small characteristic. For
each $Y$, extend its letters among the full solution set to an
independent $s$-list. At a geometric generic grid the opposite
common-solution map for that list is \'etale. The relative cotangent space is the quotient of the row
cotangent space by the incidence differentials. Since the quotient
is zero, these $s$ differentials are independent.
The $j$ differentials from $Y$ have rank $j$, so the family of
common rows is smooth there by the Jacobian criterion. In particular,
any $r$ columns cut out a smooth integral curve on suitable opens.

\subsection{Rational grids in a cell pair}

On each selected component we can impose finitely many fixed dense
open conditions, including those of the next two sections for all
choices of positions. The closure of the image in $P^s$ of each
discarded locus has dimension at most $N-1$. We may therefore
require the row tuple to avoid all these images at once.

Let $\Omega$ consist of all rational grids on the retained opens
with one row label and one column label at each vertex, all $sT$
edges legitimate, and original projections distinct within each part.
In particular, the same column label has to work for every row.
No vertex weights or edge deletions are imposed. This set is definable
and has size $O(q^N)$ by bounded multiplicity over the row product.

\begin{proposition}\label{grids:rich}
Fix along the ultrafilter a pair of bounded-complexity definable
subsets of $\widetilde P,\widetilde X$ supporting $\gg q^{2s-1}$
edges of $\Gamma$. The pair contains $\gg q^N$ grids of $\Omega$,
with the implied constant allowed to depend on the pair.
\end{proposition}

\begin{proof}
We explain the application of the marked-cover argument of
\cite[Sections~25--28]{Definable}. We use it for the \emph{full}
legitimate relation restricted to the indicated label sets, with
no common-neighbour condition on this restriction. We already
have the geometric model and actions by Proposition~\ref{thin:geometry}.

The certificate construction at the end of
\cite[Section~5, including Proposition~5.1]{Definable} applies
at this full scale. To be precise, stratify the ambient algebraic
row-label variety $L_P$ equivariantly and choose a geometrically
integral $s$-dimensional stratum carrying $\gg q^{2s-1}$ restricted
edges. Lower-dimensional strata cannot suffice by the degree bound.
The separable part of its generically finite map to $P$ gives a
geometrically integral finite \'etale row cover on opens. The
remaining radicial part recovers the row label uniquely on rational
points. The stratum need not be contained in the chosen definable
subset. Membership of \emph{both} labels in their subsets is
certified, along with legitimacy, by the top-dimensional edge
certificate for the restricted relation. Its geometrically integral
source maps generically finitely to the incidence pulled back to the
row cover and maps to $L_X$ with a single geometrically integral
image closure of dimension $s$. These are the inputs used in the
marked-cover argument. In particular we have not invoked the
thinner-graph hypothesis of the cited proposition at density $a$.

A mark over a common column records one column label with
compatible certificates at all $s$ rows. Lemma~\ref{grids:marks}
below realises the selected list on $\gg q^N$ rational row-label
tuples. The exceptional row images already excluded cost
$O(q^{N-1})$ tuples by bounded label multiplicity. We can impose
distinct original row projections on this open. Distinct columns
incident to a fixed row label have distinct original projections
by local injectivity.
\end{proof}

\begin{lemma}[Simultaneous marks on a selected list]\label{grids:marks}
For the restricted row cover and certificates just constructed,
some representative of the Frobenius coset of the marked cover
fixes one mark above each entry of a selected $T$-list.
The ordered list lies on a Frobenius-fixed component carrying
$\gg q^N$ rational row-label tuples with all these marks realised.
\end{lemma}

\begin{proof}
We choose the blocks before passing to rational points.
\begin{itemize}
\item In dimension four use~\cite[Proposition~27.3]{Definable}.
For the alternating and symmetric actions in higher dimensions
use~\cite[Corollary~27.2]{Definable}, which supplies at least
$D_X-2\ge T$ marked columns.
\item For $M_{23}$ and $M_{24}$ in the table, the adjusted block
permutation in~\cite[Proposition~27.1]{Definable} is the identity.
The simultaneous correction of~\cite[Theorem~21.1]{Definable}
works on any six positions and, for $M_{24}$, on any eight-set
which is not an octad. Use the sets chosen above.
\item For $M_{12}$ the adjusted block permutation is again the
identity. Here the cited theorem gives some six-set. In its
proof~\cite[Section~24]{Definable}, four letters are fixed and
$g$ is a nonidentity element of the derived group of their
pointwise stabiliser. Its action on the other eight is fixed-point
free. Choose a fifth letter $x$. Among the seven remaining
letters avoid both $g(x)$ and the unique hexad completion of the
first five. This gives a nonhexad moved by $g$. The support
argument of that proof applies unchanged. A nonzero annihilating
character supported there would need all six letters, since
\cite[Section~23]{Definable} excludes smaller supports. Subtracting
its translate by the lift of $g$ normalised at the four fixed
letters gives a nonzero annihilating character supported on at
most four letters, a contradiction.
\end{itemize}

In the Mathieu cases in the table the underlying geometric group
does not change after the row-cover pullback, by
\cite[Lemma~25.1]{Definable}. In the other cases the selected
lists on the row cover also project to selected lists over $P^s$,
as in~\cite[Proposition~27.3]{Definable} or by uniqueness.
Lift the corrections as in the proof of
\cite[Corollary~27.2]{Definable}. Apply \cite[Lemma~28.1]{Definable} directly
to the $T$ fixed marks just obtained. In the Mathieu cases of the
table we need a longer selected list than the $s$-list in the
statement of \cite[Theorem~28.2]{Definable}. As in its proof,
the simultaneous sheet maps from a single twist recover one label
per column by radicial recovery. The projection of the twist to
the ordered solution cover lies on a Frobenius-fixed component.
This realises the whole list on $\gg q^N$ rational row-label tuples.
\end{proof}

The proposition gives a positive count on the union of the selected
components. To reach arbitrary subsets we will need estimates on
\emph{each} of them. The geometry will always concern the underlying
component. The finite labels will enter only when counting rational
points.

\section{The two projections of a grid}\label{residual:section}

Fix a selected geometric component $G$ defined over $F$. Distinguish
one row $v$, write $z$ for the other $r$ rows, and split the columns
into an ordered $m$-list $Y$ and an ordered $r$-list $R$ of
\emph{anchors}. This splits the vertex positions into two sets.
They give maps
\[
       G\longrightarrow A,\quad g\longmapsto (v,Y),
       \qquad
       G\longrightarrow B,\quad g\longmapsto (z,R).
\]
We take $A$ to be the variety of such stars on the common-incidence
opens, and $B$ to be the variety of $r$ rows on the common curve
of $R$. Both projections are dominant by the general sublist
calculation of Section~\ref{sec:grids}. Their dimensions are
\begin{equation}\label{eq:dimAB}
     d=\dim A=s+mr,\qquad e=\dim B=rs+r=N-1 .
\end{equation}
Both bases are smooth and geometrically integral on opens.
Indeed, over $Y$ the star has fibre $P_Y$, and over $R$ the
second base has fibre $P_R^r$. The projections from $G$ are
generically smooth. Each first forgets some entries of a finite
\'etale list cover and then forgets some factors in a smooth
family of products of common-row varieties. For instance, for $B$ we first keep all $s$ rows with $R$
and then forget the distinguished row on $P_R$. The respective
relative dimensions are $r(s-m)$ and one.

We want to vary $(v,Y)$ while fixing $(z,R)$, and to repeat this
operation. In order to count the resulting walks we must control
the components of the fibre products at \emph{both} projections.

\subsection{Fixing a proper set of inputs}

Work over an algebraically closed field $k$. We first explain why
the group on common solutions is unchanged after fixing some of
the inputs as geometric parameters. All fields being compared lie
in a common algebraic closure, including inseparable elements.

For an integral variety $V$ over $k$ put
\[
 K=k(V^s),\qquad K_J=K\,\overline{k(V^J)}
 \quad(J\subseteq\{1,\ldots,s\}).
\]
The empty subproduct has function field $k$.

\begin{lemma}\label{residual:intersection}
For any two sets of positions $J,J'$,
\begin{equation}\label{residual:field-intersection}
 K_J\cap K_{J'}=K_{J\cap J'}.
\end{equation}
In particular,
\[
 \bigcap_{i=1}^s K_{\{1,\ldots,s\}\setminus\{i\}}=K.
\]
These identities hold in arbitrary characteristic.
\end{lemma}

\begin{proof}
Extend the constants first to $\overline{k(V^{J\cap J'})}$. The remaining positions form three disjoint groups, namely $J\setminus J'$, $J'\setminus J$, and the positions outside their union. Over the enlarged algebraically closed field, each finite subextension of the algebraic closure of either of the first two function fields is represented by an integral generically finite cover of the corresponding factor. Such a cover is geometrically integral. Its product with a cover of the other factor and with the third factor is therefore integral.

Restricting to finite flat opens shows that the degree of this product cover is the product of the two degrees. Thus the two finite extensions remain linearly disjoint after adjoining the function fields of the other factors. This conclusion applies to their specified embeddings in the common algebraic closure. Indeed their tensor product over the generic base is a field, so its map to the compositum is injective. This argument uses neither separability nor an assumption that the finite extensions are Galois. Taking the union over the finite subextensions proves \eqref{residual:field-intersection}. Iterating it proves the last assertion.
\end{proof}

\begin{lemma}\label{residual:even-lift}
Let $H$ be one of the full solution groups in either orientation. Every even permutation of the $s$ input positions has a lift to the splitting field that fixes every solution individually.
\end{lemma}

\begin{proof}
An input permutation preserves the unordered solution set. Any lift to its splitting field induces a permutation in $N_{S_D}(H)$, and two lifts differ by an element of $H$. Composition therefore defines a homomorphism
\[
 S_s\longrightarrow N_{S_D}(H)/H.
\]
The target is abelian in every case under consideration. For $A_D$ it has order two and for $S_D$ it is trivial. The binary affine and Mathieu actions are self-normalising, except for $M_{22}$, whose normaliser is $M_{22}\rtimes C_2$. These permutation-normaliser facts and the construction of the homomorphism are recorded in \cite[Lemma~18.1 and Sections~19--20]{Definable}.

Since $[S_s,S_s]=A_s$, an even position permutation has trivial image in the quotient. Its lift acts on the solutions by an element of $H$. Composing with the inverse of that element gives a lift fixing each solution individually. No compatible choice of lifts for different permutations is needed.
\end{proof}

\begin{lemma}\label{residual:proper}
Let $s\ge3$ and let $E/K$ be the splitting field of a finite
separable problem on $V^s$, with the solutions generating $E$
over $K$. Suppose each even permutation $\sigma$ of the positions
has a lift $\tau\in\operatorname{Aut}(E)$ fixing every solution and
carrying $k(V^J)$ onto $k(V^{\sigma(J)})$ for every $J$, including
the empty and full sets.
Then the full group on the solutions survives after adjoining
$\overline{k(V^J)}$ for any proper subset $J$ of the positions.
\end{lemma}

\begin{proof}
Extend a lift to the ambient algebraic closure. For the complement
$J_i$ of position $i$ write
\[
                  H_i=\Gal(E/(E\cap K_{J_i})).
\]
This is the group after the indicated base change, viewed as a
subgroup of $\Gal(E/K)$. A lift taking $i$ to $i'$ transports
$H_i$ to $H_{i'}$. It also centralises $\Gal(E/K)$, since it fixes
all solutions and the permutation representation is faithful.
Thus the $H_i$ are equal by transitivity of the even permutations.
Their fixed fields in $E$ coincide and lie in
$\bigcap_i K_{J_i}=K$ by Lemma~\ref{residual:intersection}.
This gives the full group in each case and hence for every smaller
subproduct.
\end{proof}

\subsection{The star projection}

\begin{proposition}\label{residual:group}
The geometric generic fibre of $G\to A$ is integral for every
selected ordered component and every split of the indicated sizes.
\end{proposition}

\begin{proof}
Set $k=\overline F$, $k_0=\overline{k(Y)}$.
We take two successive geometric generic fibres, first by
closing $k(Y)$ and then by closing $k_0(v)$.

\paragraph{An independent square.}
Take an ordered independent $s$-list containing $Y$. Such a
completion exists among the full solution set. It need not be
contained in our $T$-list. The associated component of the
$s$-by-$s$ grid dominates both vertex products. Over an open
of the column product $X^s$ it is a finite \'etale cover given
by one orbit on ordered row solutions. In this transposed
problem Lemmas~\ref{residual:even-lift} and~\ref{residual:proper}
show that the whole group survives after adjoining $k_0$, since
$m<s$. Thus this particular orbit stays transitive. The geometric
generic $Y$-fibre of the square is integral. Indeed every component
after this extension of constants dominates the remaining column
product, by finite \'etaleness on the open. Checking on this open suffices. The generic fibre before
extending constants is integral, and its coordinate rings embed
in its function field. These injections persist after extension
of constants by flatness. The function field tensored with
$k_0$ is a domain by the connected finite \'etale calculation
over the remaining column product.

\paragraph{Reading the square over its rows.}
Before closing $k(Y)$, the splitting group of the remaining
columns over the incidence of $Y$ and the $s$ rows is the
pointwise stabiliser $J=(G_X)_{(Y)}$. This follows by adjoining
the ordered $m$ entries in the original splitting field.
After closing $k(Y)$ the base is an open of $P_Y^s$ over $k_0$.
The resulting group $J_0$ is normal in $J$, since the constant
extension is normal. The preceding paragraph says that $J_0$
is transitive on the orbit of the ordered $s-m$ further entries of
the independent square. Here we use that forgetting these entries
over general rows and $Y$ is finite \'etale. We check the required
consequence for our full list of $r$ anchors.

\begin{itemize}
\item When $s=4$, $T=s$. Choose the square to be the specified
component itself. Then the orbit just obtained is precisely its
ordered anchor orbit.
\item For $s\ge5$ in the alternating and symmetric actions,
$J$ is $A_n$ or $S_n$ on $n=D_X-m\ge s+1$ letters. All $s$-lists
are independent and form one orbit. Thus $J_0$ is transitive on
single remaining letters and contains $A_n$ by normality, since
$n\ge6$. This suffices for ordered $r$-tuples because $r\le n-2$.
\item For $M_{12}$ in dimension five, $J$ has order $720$ by
sharp five-transitivity. The square gives transitivity of $J_0$
on all $10\cdot9\cdot8=720$ ordered triples of remaining letters.
Hence $J_0=J$.
\item The two-point stabilisers in $M_{23}$ and $M_{24}$ and
the three-point stabiliser in $M_{24}$, all pointwise, are
respectively $\PSL_3(4)$, $M_{22}$ and $\PSL_3(4)$.
They are simple and transitive on the remaining letters
\cite[Section~7]{Cuypers}. Projection of the square orbit
onto its first additional letter makes $J_0$ transitive on those
letters too. Thus $J_0=J$.
\end{itemize}
In all cases our specified ordered orbit of $R$ remains transitive
after closing $k(Y)$, even if we had several possible orbits.
Over $k_0$ this gives an integral finite \'etale cover of an open
of $P_Y^s$.

\paragraph{The distinguished row.}
Use Lemma~\ref{residual:proper} on this last cover with
$V=P_Y$ and constants $k_0$, taking its splitting field in the
faithful action on ordered anchor lists. The even row lifts from
Lemma~\ref{residual:even-lift} fix all columns, in particular
$Y$ and every such list. On extending to the ambient closure
they preserve $k_0$ setwise and preserve the splitting field
generated by these lists. Since they fix $k(Y)$ pointwise, they
transport the subproduct fields of $P_Y^s$ over $k_0$ according
to the row permutation. Closing the coordinate field of the single row
$v$ leaves the anchor-list action transitive. The remaining base
is an open of the integral product $P_Y^r$ over
$\overline{k_0(v)}$, and the connected finite \'etale cover is
integral. Since $k_0$ is algebraic over $F(Y)$,
$\overline{k_0(v)}=\overline{F(A)}$. This is the geometric generic
star fibre, of dimension $r(s-m)$.
\end{proof}

\subsection{The projection to the other positions}

For $G\to B$ we can allow a disconnected geometric generic fibre.
The reason is that we will never have to centre a function on this
side. We can remember a finite additional coordinate.

\begin{lemma}\label{lem:hinge}
On dense opens over $F$ there is a finite \'etale cover $B'\to B$
and a factorisation $G\to B'\to B$ such that the two projections
from $G$ to $A$ and $B'$ are smooth with geometrically integral
fibres over their images. Their relative dimensions are unchanged.
\end{lemma}

\begin{proof}
Take the relative algebraic closure of $F(B)$ in $F(G)$.
It is finite separable, since the map to $B$ is generically
smooth. The extension of $F(G)$ over this intermediate field
is regular. Normalising $B$ in the intermediate field and
shrinking gives a finite \'etale cover $B'\to B$ and, on an
open of $G$, the factor map to $B'$. Its geometric generic
fibre is integral by regularity. The cover is geometrically
integral, since it is dominated by the geometrically integral $G$.

For both projections use the smooth loci and spread geometric
irreducibility of the generic fibres to dense opens in the bases
\cite[Tag~0559]{Stacks}. Smoothness already gives geometric
reducedness. Restrict $G$ to the common open. Further
open restrictions preserve smoothness and keep each nonempty
fibre geometrically integral. The images of the smooth maps
are open.
\end{proof}

In particular every rational grid in this open already supplies
a rational point of $B'$ by the factor map. We make no choice of
a rational lift for arbitrary points of $B$. The fibres over $B'$
are curves, and their tangents in $G$ agree with the tangents
along $B$, since $B'\to B$ is \'etale.

\section{Moving a star along curves}\label{sec:motion}

Our goal is to apply Proposition~\ref{prop:paths} to $G$ with
bases $A$ and $B'$. Fixing $(z,R)$ leaves a curve. One such curve
has little freedom in $A$, but we can start again with a different
choice of $(z,R)$ at each step. We will show that the directions
of the curves through a general star span its tangent space.
This will prove dominance for walks of length $d=\dim A$,
measuring length in steps from star to star.

\subsection{Exchanging one anchor}

Work at a geometric generic row tuple, with a particular ordered
$T$-list on $G$. We will have to test one column at a time,
occasionally holding another column fixed in the other part of the
split. We say that a split $(Y,R)$ \emph{allows exchanges} if for
each $x\in R$ some element of $G_X$ fixes $Y$ pointwise and takes
$R$, as a set, to
\[
                   (R\setminus\{x\})\cup\{x'\},
        \qquad x'\notin R,\qquad R\cup\{x'\}\ \text{independent}.
\]
The other anchors may be permuted. We always apply the group
element to the entire ordered list. This keeps us on the same
ordered component, without assuming that arbitrary permutations
of the positions do so.

\begin{lemma}\label{lem:exchange}
Given distinct column positions $i,j$, one can choose a split
allowing exchanges with $i$ in $Y$ and $j$ in $R$.
\end{lemma}

\begin{proof}
For a natural alternating or symmetric action, fix all the
entries except the anchor to be moved. There are at least three
letters left since $T\le D_X-2$. Every distinct $s$-list is
independent. Thus every split works.

Suppose $s=4$, so $Y$ consists of the tested entry alone. Fix
the other three letters of the list when moving $x$. By the
residual orbits in~\eqref{thin:orbits} the orbit of $x$ has at
least three members. By Lemma~\ref{thin:quad} a different member
works unless the closure of $R$ is a six-point block in degree
twenty-two. In that case the orbit of $x$ has size sixteen by
independence of the selected list, so it contains a point outside
that block.

For $M_{12}$ with $s=5$ fix the ordered pair $Y$ and cycle
the three other anchors. Sharp five-transitivity gives a unique
element with these images, of order three. It fixes the sixth
point completing those five letters to a hexad. It has exactly
three fixed points, since their number is divisible by three and
a nonidentity element cannot fix five. Thus it moves $x$, which
is not the hexad completion. Five-transitivity gives independence.
Again every split works.

\paragraph{The Witt plane.}
For the remaining cases we use a description that explains the
specific restrictions on the selected lists. Fix three letters
of $M_{24}$ individually. The stabiliser acts on the other
twenty-one as $\PSL_3(4)$ on $\PP^2(\F_4)$. An octad meeting the
three letters in just one has its other seven points in a
Baer subplane, a copy of $\PP^2(\F_2)$. An octad disjoint from
the three letters is the symmetric difference of two lines.
These are the blocks in the construction of the Witt design in
\cite[Sections~6--7]{Cuypers}. The field of four elements here
belongs to the permutation model, independently of the field
of our incidence.

\paragraph{Four anchors.}
In $M_{23}$ let $a_0$ be the fixed letter in the twenty-four-point
model. The heptad through the four anchors avoids $Y$, by selection.
Fix the three letters $\{a_0\}\cup Y$. The octad obtained by
adjoining $a_0$ to this heptad meets the three in just $a_0$.
Thus the anchors lie in a Baer subplane $\Pi_0$.

We can move any one of the four anchors outside $\Pi_0$ while
fixing the other three. If the other three are collinear, the
anchor to be moved lies off their line, since a subplane line
has just three subplane points. Taking this line at infinity,
the affine translations lie in $\PSL_3(4)$ and act transitively
on the affine points. Otherwise take the three anchors as
coordinate vertices, choosing the coordinates so that $\Pi_0$
is the binary subplane. This is possible by extending the three
points to a projective frame in $\Pi_0$. In these coordinates the
frame generates the binary subplane by joins and intersections.
For $\omega$ of order three in $\F_4^\times$ use
$\diag(1,\omega,\omega^2)$. The fourth point has at least two
nonzero binary coordinates, and their images have unequal
multipliers. Thus its image is outside $\Pi_0$. Both changes of
coordinates are harmless since $\PSL_3(4)$ is normal in
$\PGL_3(4)$. The new point lies outside the heptad through $R$,
as required for independence.

For $M_{24}$ in dimension five choose an auxiliary letter $a_0$
outside the six-list so that the octad through $R\cup\{a_0\}$
avoids $Y$. For each $y\in Y$ only the three further letters
of the octad through $R\cup\{y\}$ could cause a failure. Hence
at most six of eighteen choices are forbidden. Use the preceding
argument fixing $a_0$ as well as $Y$. Every five-list is
independent in this action.

\paragraph{Five anchors.}
In dimension six the eight-set $S$ has no seven points in an
octad. For each octad meeting $S$ in six points mark the
complementary pair in $S$. These pairs form a matching. Indeed
two distinct octads intersect in at most four points. Choose
a triple $Y$ containing position $i$, avoiding $j$ and containing
no marked pair. This is possible by choosing two more points in
succession, each time avoiding the mates of the points already
chosen. The unique octad $O$ through $R=S\setminus Y$ avoids
$Y$, since otherwise $Y$ contains a marked pair.

In the plane for the three letters $Y$, write
$O=(L\cup M_0)\setminus\{c\}$ for lines meeting at $c$.
Their four-point halves contain the five anchors in proportions
$(4,1)$ or $(3,2)$, say with the larger part on $L$. We use
the following elementary freedom. For a point $p$ off $L$,
every projectivity of $L$ lifts to an element of $\PSL_3(4)$
fixing $p$. In adapted coordinates take the block matrix
$\diag(D,\det(D)^{-1})$ for $D\in\GL_2(4)$. On the five points
of $L$, $\PGL_2(4)$ is $A_5$ by its faithful action of order
sixty. In particular one may preserve a triple as a set while
swapping the remaining two points, by also transposing two of the
three points in the triple.

In the $(4,1)$ case move the lone point outside $O$ by translation
with axis $L$. To move one of the four points instead, fix the
lone point and interchange the chosen point with $c$ on $L$,
preserving the other three as a set.

In the $(3,2)$ case first move a point on $M_0$, writing $p$ for
the other one. Preserve the triple on $L$ and interchange the
two missing points $c,u$ of $L$ by a lift fixing $p$. This takes
$M_0=pc$ to $pu$, so the point to be moved lands outside $O$.

Finally suppose we remove one of the three points on $L$.
The other four form a projective frame, two on each line.
Its full $S_4$ acts in $\PSL_3(4)$. Indeed, for the standard
binary frame the permutations act in $\GL_3(2)=\SL_3(2)$.
Changing the frame conjugates this group in $\PGL_3(4)$, where
$\PSL_3(4)$ is normal. On each of its six sides
omit the two vertices and the intersection with the opposite side.
The twelve points left form one orbit. Indeed the group is transitive
on sides, and the transposition of the endpoints of a side fixes
its diagonal point and swaps the two other nonvertices, since the
induced permutation is a nonidentity involution on a projective
line in characteristic two. The point removed on $L$ is among
these twelve, whereas $O$ has just eight points. Some frame
permutation thus moves it outside $O$.
In every case $R$ together with the replacement is independent,
since the replacement is outside its unique octad.
\end{proof}

\subsection{Directions in the tangent space of a star}

For an incident pair $(p,x)$ let
\[
      \alpha_{p,x}\in T_p^*P,\qquad \beta_{p,x}\in T_x^*X
\]
be the two partial differentials of a local equation of $I$.
Replacing the equation by a unit multiple scales both covectors
by the same nonzero factor. We work at general points throughout.
For $a=(v,Y)\in A$ and $g\in G_a$, let $\ell_g$ be the image in
$T_a A$ of the tangent line of the fibre of $G\to B'$ at $g$.

\begin{lemma}\label{lem:directions}
For a split allowing exchanges, the lines $\ell_g$ for $g$ above
a general star $a$ span $T_a A$.
\end{lemma}

\begin{proof}
First hold the $r$ other rows $z$ fixed as well. If $u=\dot v$,
the equations along the curve over $(z,R)$ give
\begin{equation}\label{eq:motion}
       u\in L_R=\bigcap_{x\in R}\ker\alpha_{v,x},\qquad
       \dot y=-\alpha_{v,y}(u)\,h_y(z)\quad(y\in Y).
\end{equation}
Here $h_y(z)$ is determined by
\[
        \beta_{v,y}(h_y(z))=1,\qquad
        \beta_{z_i,y}(h_y(z))=0\quad(1\le i\le r).
\]
Indeed these $s$ column covectors form a basis by \'etaleness
of the common-column map. The row covectors from $R$ are
independent by Section~\ref{sec:grids}, so $L_R$ is a line.
Along the fibre over $B'$ we have $\dot z=\dot R=0$.
A zero $u$ would also force all $\dot y=0$ and so kill the
entire grid tangent. The tangent of the curve therefore gives
the entire line in~\eqref{eq:motion}.

As we exchange anchors, $h_y(z)$ stays the same. The lines $L_R$
span $T_vP$. To see this, any covector vanishing on the original
line is a linear combination of the $\alpha_{v,x}$ for $x\in R$.
On the line obtained by replacing $x$ all the other covectors
vanish, and $\alpha_{v,x}$ does not. The latter assertion follows
from independence of $R\cup\{x'\}$ and \'etaleness in the opposite
orientation. Thus if the combination vanishes on every replacement
line then every coefficient is zero. The exchanged grids are on
the same ordered component, and all open conditions can be imposed
simultaneously by intersecting finitely many translates on the
splitting cover.

It follows that for fixed general $z$ the span contains the graph
\begin{equation}\label{eq:motion-graph}
      \left\{\left(u,\big(-\alpha_{v,y}(u)\,h_y(z)\big)_{y\in Y}\right)
                      : u\in T_v P\right\}.
\end{equation}
We now vary $z$ to obtain the directions with $u=0$.

Fix the general $(v,Y)$. The $r$ rows in $z$ can range over a
dense open in $P_Y^r$, by the finite dominant projection used in
Proposition~\ref{residual:group}. Choose $s$ general test rows
$p_1,\ldots,p_s$ on $P_Y$. Each deletion of one test row lands in
the open admitting all the exchanges above. For each $y\in Y$ the
$s$ covectors
$\beta_{p_i,y}$ form a basis, and so do any $r$ of them together
with $\beta_{v,y}$. These are nonempty open conditions.
In fact a general $s$-tuple on $P_Y$ over general $Y$ occurs in
a grid over general rows by Section~\ref{sec:grids}, so we may
apply the common-column \'etaleness test. The same holds with
one row distinguished as $v$, and we have only finitely many
subtuples to consider.

Fix $y$ and let $e_i$ be dual to $\beta_{p_i,y}$. Taking $z$ to
consist of all the test rows except $p_i$ gives
\[
                   h_y(z)=e_i/\beta_{v,y}(e_i).
\]
The denominators are nonzero by the second basis condition.
These $s$ vectors are affinely independent in the hyperplane
$\beta_{v,y}=1$, since they are even linearly independent.
Subtract the last vector from each of the first $s-1$. Comparing
coefficients in this basis shows that the differences form a basis
of $\ker\beta_{v,y}$, even in characteristic dividing $s$.

The $\alpha_{v,y}$ for $y\in Y$ are independent. Choose $u$ on
which one of them takes value one and the others take value zero.
Subtracting~\eqref{eq:motion-graph} at two choices of $z$, with
this same $u$, gives the differences just obtained in that one
coordinate. We get the entire vertical tangent
$\bigoplus_{y\in Y}\ker\beta_{v,y}$ of $A\to P$. One graph
in~\eqref{eq:motion-graph} already projects onto $T_vP$, completing
the proof.
\end{proof}

\subsection{The walk through the diagonal}

\begin{proposition}\label{prop:gridwalk}
For any split allowing exchanges, $G\to A,B'$ satisfies the
geometric walk criterion of Proposition~\ref{prop:paths}
with $j=d$ on suitable opens.
\end{proposition}

\begin{proof}
Use the smooth maps of Lemma~\ref{lem:hinge}. A step is a pair
of grids with the same point in $B'$. The map
$G\times_{B'}G\to G$ to its first grid is a base change of
$G\to B'$. It is smooth with geometrically integral nonempty
fibres. Composing with $G\to A$ gives the same properties over
the open image, by taking the total space over each integral
geometric fibre. Indeed a smooth map to an integral base with
integral nonempty geometric fibres has integral total space,
since it is flat with integral generic fibre. The same argument
applies to the second grid. Iterating by fibre product over $A$
therefore gives geometrically integral $W_j$ of dimension
$d+j(2N-d-e)$. We restrict $A$ to the common image of the two
step maps, which are interchanged by reversing a step.

At a general $a$ choose $d$ grids $g_1,\ldots,g_d$ over $a$
whose lines $\ell_{g_i}$ supply a basis of $T_a A$, using
Lemma~\ref{lem:directions}. Take the walk of diagonal pairs
$(g_i,g_i)$. At step $i$ lift an incoming tangent vector
$\dot a_{i-1}$ to $T_{g_i}G$ using smoothness over $A$.
Use this lift in both copies and add to the second copy any
vector tangent to the fibre over $B'$. The two derivatives in
$B'$ still agree, while the outgoing vector in $A$ is
\[
                 \dot a_i=\dot a_{i-1}+w_i,\qquad
                               w_i\in\ell_{g_i}.
\]
We can prescribe both endpoints since the $w_i$ can sum to
any desired difference. The iterated fibre product is smooth over $A$, so $W_d$ is
smooth at this diagonal walk. Surjectivity of the endpoint
differential proves dominance. The diagonal supplies just this
test point. Integrality of the whole walk space is what permits
the exceptional-fibre estimate of Proposition~\ref{prop:paths}.
\end{proof}

A label cover of a grid might split at either projection.
The argument above used no label cover. In applying the walk
criterion to a labelled grid, we put the labels of $v,Y$ on
the star and those of $z,R$ on the other side, over $B'$.
Each underlying rational grid gives its own point of $B'$.
The multiplicity is bounded, and the requirement that all edges
be legitimate is a definable restriction. These are exactly the
allowances in Proposition~\ref{prop:paths}.

\section{Counting on arbitrary subsets}\label{sec:count}

We now bring the two arguments together. The grid walk controls
a function on a star after its cell means have been removed. To
control those means we will use a simpler walk, starting at a
single column. The order of these two partitions matters.

\subsection{The partitions}

For the rest of the proof the vertices carry their actual labels.
All counts use the measures of Section~\ref{sec:prelim}, with
the exponents given below. On a vertex label set the mass per
label is $q^{-s}$. On tuples of independent vertex variables
we use product measure. A $k$-star is a row with $k$ labelled
columns incident in the full underlying relation $I$, without
requiring legitimacy. Give each such tuple mass
$q^{-d_k}$, where $d_k=s+kr$. Its total mass is bounded by
the full degree bounds and bounded multiplicities of labels.
A zero-star is a single row. We allow repeated columns in these
auxiliary estimates.

We describe all the partitions before choosing the cells that
carry the surviving edges. All restrictions used to obtain the
partitions are definable. They include no arbitrary vertex
indicators or deletion sets.

\paragraph{From a star to the other grid positions.}
For each selected component, every split allowing exchanges and every
distinguished row, apply Proposition~\ref{prop:gridwalk} and the
walk criterion to the corresponding labelled part of $\Omega$.
Use the dimensions in~\eqref{eq:dimAB} and normalise grids by
$q^{-N}$. This gives a partition of the good $m$-stars into
boundedly many cells of mass $\asymp1$. All grids of $\Omega$
on the component already project into the indicated open of the
star domain by Section~\ref{sec:grids}. In each application, stars
discarded within this domain have mass $O(q^{-1})$.
Their inverse image in the grid count has mass $O(q^{-1})$
by~\eqref{eq:degrees}. We keep each such partition separately.

\paragraph{From a column to the rest of a star.}
For $1\le k\le m$ apply Theorem~\ref{thm:walk} to the incidence
from one column to the remaining $(k-1)$-star, first for all
$k$-stars, and at $k=m$ also for the restriction to each cell
just constructed. The dimensions and total exponent in
\eqref{eq:degrees} are $s,d_{k-1},d_k$ respectively. Indeed a
fixed column has $O(q^{kr})$ completions and a fixed remaining
star has $O(q^r)$ choices for the column. For a pair of columns
over different points of $X$, the number of common
completions is at most
\[
              O(q^{s-2+(k-1)r})=O(q^{2d_k-2s-d_{k-1}}),
\]
by separation of the neighbourhood divisors. There are only
$O(1)$ partners above the same vertex. This proves the walk
hypothesis by the common-neighbour test, since $d_k-d_{k-1}=r$.
Make these partitions on the column labels for every possible
tested position.

\paragraph{From a row to its anchors.}
For $j\in\{1,r\}$ consider the incidence from one row to a $j$-tuple
of column labels, using $I$. Restrict the tuples to an open
on which there are $O(q^{s-j})$ possible row labels, as supplied
by Section~\ref{sec:grids}. For $j=1$ use all columns.
These opens were imposed when defining $\Omega$. Here the dimensions
are $s,js$ and the total exponent is $d_j$. The degree on the
row side is $O(q^{jr})$. Two rows over distinct vertices have
$O(q^{j(s-2)})=O(q^{2d_j-2s-js})$ common tuples, and
$d_j-js=s-j\ge1$. This gives the row partitions for the
anchor estimates below.

\paragraph{On the vertex products.}
Use Theorem~\ref{thm:walk} in each direction on $\Gamma$ as
in Lemma~\ref{mix:support}. Also apply the full product case
from one row to the other $s-1$ rows, with the bounded definable
multiplicity counting all grids of $\Omega$ on that row tuple.
The total exponent is $N=s^2$. We use the row kernel only after all the column
weights have become constant on their cell. We must already
account for this cell condition when we construct the kernel.
Take the common refinement of the column partitions already
obtained, and use a separate row kernel for each column cell,
requiring all $T$ columns in that cell. Do this for every row
position, then refine the row partitions. At each refinement of
vertex partitions, omit the union of the exceptional sets and
any cells of size $O(q^{s-1})$. The total omitted size is still
$O(q^{s-1})$ on each side. A function supported on one final cell
and centred there sums to zero on every earlier cell on its side.

\subsection{The densities that must be retained}

Inside the two supports of sizes $O(\lambda q^s),O(\mu q^s)$
given by Proposition~\ref{thin:geometry}, choose a pair of final
cells $U_0,V_0$ carrying $\gg aq^{2s-1}$ surviving edges.
Indeed the omitted vertices cost $O(q^{2s-2})$ edges.
Let $u$ and $w$ be the indicators of the respective support
subsets within these cells, extended by zero. Write
\[
 \rho=\frac{\sum u}{|U_0|},\qquad \sigma=\frac{\sum w}{|V_0|},
 \qquad \bar u=\rho 1_{U_0},\qquad \bar w=\sigma 1_{V_0}.
\]
The chosen labels span $\asymp aq^{2s-1}$ legitimate edges before
deletion. The two replacements in Lemma~\ref{mix:support} cost
$O(q^{2s-1-1/2})$. As there, the full cell pair must therefore
carry $\asymp q^{2s-1}$ legitimate edges, whence
$\rho\sigma\asymp a$. Since $\rho\ll\lambda$,
$\sigma\ll\mu$ and $\lambda\mu\asymp a$, we have
$\rho\asymp\lambda$, $\sigma\asymp\mu$, and $\rho\ll\sigma$.
It follows that our target mass
\begin{equation}\label{eq:target}
    \Delta=\rho^s\sigma^t
        =(\rho\sigma)^{(s+t)/2}(\sigma/\rho)^{(t-s)/2}
        \gg a^M
            \qquad\text{satisfies}\qquad q\Delta\to\infty .
\end{equation}

We count grids in $\Omega$ with all row labels in $U_0$ and
all $T$ column labels in $V_0$. By Proposition~\ref{grids:rich}
their unweighted mass is $\asymp1$. Put the weight $u$ on
each row and $w$ on the first $t$ columns, called the active
columns. The others carry $1_{V_0}$. During averaging, a weight
$u$ or $w$ can have been replaced by $\bar u$ or $\bar w$.
We will show that each signed replacement costs at most
\begin{equation}\label{eq:budget}
          O(q^{-1/2}\Delta^{1/2}+q^{-1})=o(\Delta).
\end{equation}
The factors of $\Delta$ in this estimate will come from the
two sides of one application of Cauchy--Schwarz.

\subsection{The two norm estimates}

\begin{lemma}\label{lem:star}
On full $k$-stars, $0\le k\le m$, the integral of the product of
the row and column weights is $O(\rho\sigma^h)$ when $h$ of the
columns are active. For an $m$-star let $f$ be this product with
one active column replaced by $w-\bar w$. Then
\[
   \|f\|_2^2\ll\rho\sigma^h,\qquad
   \left|\int_C f\right|\ll q^{-1/2}(\rho\sigma^h)^{1/2}
\]
on every star cell $C$ chosen for a grid walk. The norm bound
also holds on the full star space.
\end{lemma}

\begin{proof}
We induct on $k$. The row alone has integral $O(\rho)$. A column
without an active weight can be dropped at bounded cost by the
full degree bound. For an active column write $w=\bar w+(w-\bar w)$.
The constant part costs $O(\sigma)$ times the integral for the
remaining star, including when the column was already averaged.
For the centred part apply~\eqref{eq:mixing} from this column to
the remaining star, followed by Cauchy--Schwarz. The column norm
is $O(\sqrt{\sigma})$. The other factor has squared norm
$O(\rho\sigma^{h-1})$ by induction, since all remaining weights
are in $[0,1]$. Thus the error is
$O(q^{-1/2}\sqrt{\rho\sigma^h})=O(\rho\sigma^h)$ since
$\rho\sigma^h\ge\Delta$ and $q\Delta\to\infty$. This proves the induction. The same centred
estimate for the kernel restricted to $C$ proves the second
inequality. For the first use $(w-\bar w)^2\le 2(w+\bar w)$
and apply the nonnegative bound.
\end{proof}

\begin{lemma}\label{lem:anchors}
For $j=1,r$ and a labelled $j$-tuple $R$ on the anchor open put
\[
           x_j(R)=q^{j-s}\!\sum_{p:\,p\sim R} u(p),
\]
where incidence means adjacency in $I$ to every underlying entry.
There is a function $b_j$ with
\begin{equation}\label{eq:anchor-var}
 0\le b_j\ll\rho,\qquad 0\le x_j\ll1,\qquad
       \int |x_j-b_j|^2\ll q^{-1}\rho .
\end{equation}
Here and below the mass on a $j$-tuple of anchors is $q^{-js}$.
\end{lemma}

\begin{proof}
Take $b_j$ to be the same sum using $\bar u$.
The degree bound gives both pointwise estimates. The difference
is the image of $u-\bar u$ under the row-to-anchor operator,
and $\|u-\bar u\|_2^2\ll\rho$. Apply~\eqref{eq:mixing}.
\end{proof}

Fix an active column to be tested, a split allowing exchanges
with this column in $Y$, and a distinguished row $v$. Write
$h$ for the number of active entries in $Y$, so $R$ has $t-h$
active entries. All row weights are still $u$.
Write $f$ for the signed product on $(v,Y)$ as in
Lemma~\ref{lem:star}. On the other side write $g$ for the
product on $(z,R)$ pulled back to the labelled points over
$B'$. We may multiply $g$ by any further function of these
positions of absolute value at most one. In particular this
allows the indicator of a deleted edge there.

With $\mathcal T$ the corresponding grid operator, set $f_*$ to
zero on the omitted stars in its domain and equal to $f$ on
the other stars. We claim
\begin{equation}\label{eq:twonorms}
       \|\mathcal T f_*\|_2^2\ll q^{-1}\rho\sigma^h,\qquad
                  \|g\|_2^2\ll \rho^r\sigma^{t-h}.
\end{equation}
Indeed, project $f_*$ onto the functions constant on each retained
star cell and zero outside. By Lemma~\ref{lem:star} the projection
has squared norm
\[
             \sum_C \frac{|\int_C f|^2}{\int_C 1}
                              \ll q^{-1}\rho\sigma^h
\]
since each retained cell has mass $\asymp1$. On it use the bounded norm of $\mathcal T$.
On the orthogonal remainder use~\eqref{eq:mixing} and the first
bound of that lemma.

For the other estimate, write $W(R)$ for the product of all the
column weights on $R$. Summing the $r$ rows first and using the
bounded degree of $B'\to B$ gives
\[
          \|g\|_2^2\ll \int W(R)x_r(R)^r .
\]
Here $x_r$ normalises each row sum by $q$, as $s-r=1$.
By~\eqref{eq:anchor-var} and $r\ge2$ we have
$x_r^r\ll\rho^r+|x_r-b_r|^2$. Also $0\le W\le1$ and
$\int W\ll\sigma^{t-h}$ by the product measure on the anchors.
The bound is therefore $O(\rho^r\sigma^{t-h}+q^{-1}\rho)$,
which proves~\eqref{eq:twonorms} since
$\rho^{r-1}\sigma^{t-h}\ge\Delta$ and $q\Delta\to\infty$.

\subsection{Averaging and deletion}

\begin{proposition}\label{density:lower}
The weighted grid count with weights $u$ on all rows and $w$ on
the active columns, normalised by $q^N$ and with all other columns
restricted to $V_0$, is $\gg\Delta$.
\end{proposition}

\begin{proof}
Replace each active column in turn by its average. On each
component choose a split for the column being replaced by
Lemma~\ref{lem:exchange}. First remove the grids above the
exceptional stars for this test, at cost $O(q^{-1})$ in the
normalised signed sum. On the rest the difference is
$\int g\,\mathcal T f_*$. Cauchy--Schwarz and~\eqref{eq:twonorms}
bound it by
\[
               O\left(q^{-1/2}
                  (\rho\sigma^h)^{1/2}(\rho^r\sigma^{t-h})^{1/2}
                 \right)=O(q^{-1/2}\Delta^{1/2}).
\]
This proves~\eqref{eq:budget} after summing over the boundedly
many components. The exceptional stars were discarded before
Cauchy--Schwarz. Keeping their mass inside a square root would
be too costly.

After the column replacements, the common factor is $\sigma^t$.
Replace the rows one at a time using the row product kernel for
$V_0$. The centred row has norm $O(\sqrt\rho)$ and the product
on the others has norm $O(\rho^{r/2})$. Thus each replacement
costs $O(q^{-1/2}\sigma^t\rho^{s/2})$, within~\eqref{eq:budget}.
The final count is $\Delta$ times the unweighted mass of the
grids in the cell pair. This mass is bounded below by
Proposition~\ref{grids:rich}.
\end{proof}

\begin{proposition}\label{density:deleted}
Let $\mathcal D$ be any set of $b_0q^{2s-1}$ legitimate labelled
edges, with $b_0=o(a)$. The part of the count in
Proposition~\ref{density:lower} whose first $t$ columns use at
least one edge of $\mathcal D$ is $o(\Delta)$.
\end{proposition}

\begin{proof}
Mark a row and an active column, and require their edge to belong
to $\mathcal D$. When averaging any \emph{other} active column,
choose a distinguished row different from the marked row.
Work component by component as in Proposition~\ref{density:lower}.
Use Lemma~\ref{lem:exchange} to put the tested column in $Y$ and
the marked column in $R$. The extra indicator then depends only
on $(z,R)$, so~\eqref{eq:twonorms} applies with this indicator in
$g$. Each replacement still costs~\eqref{eq:budget}. In particular
we need no definability for $\mathcal D$.

Factor out $\sigma^{t-1}$ and keep all the row indicators.
For a marked column label $x$ set
\[
                  y(x)=q^{1-s}\sum_{p:\,(p,x)\in\mathcal D}u(p).
\]
We have $0\le y\le x_1\ll1$ and $\int y\le b_0$.
For each choice of $x$ and the $s$ rows there are boundedly many
grid completions by finiteness over the row product. Summing the
rows separately therefore bounds the remaining normalised mass
by a constant times
\[
    \int w(x)y(x)x_1(x)^r
       \ll \rho^r b_0+\int|x_1-b_1|^2
       \ll \rho^r b_0+q^{-1}\rho .
\]
Here the normalisation is exact, since $s+s(s-1)=N$.
After restoring $\sigma^{t-1}$, the first term divided by $\Delta$
is $O(b_0/(\rho\sigma))=o(1)$. The corresponding ratio for the second term is
$O((q\rho^{s-1}\sigma)^{-1})=O((q\Delta)^{-1})=o(1)$. Sum over the $st$
possible marked positions.
\end{proof}

\section{Packing and the remaining gap}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Each original edge deleted in~\eqref{eq:a} has boundedly many
legitimate labelled lifts. The set of all these lifts therefore
has size $o(aq^{2s-1})$. By Propositions~\ref{density:lower}
and~\ref{density:deleted} a grid on the chosen vertices survives
the deletions on its first $t$ columns. The other $T-t$ columns
may now be discarded. The original projections are distinct
within each part, giving a $K_{s,t}$ in the graph left by a
maximal packing. This is a contradiction.
\end{proof}

\begin{corollary}\label{cor:ordinary}
For a simple graph on at most $Cq^s$ vertices defined by fixed
first-order formulas, Theorem~\ref{thm:main} and
Corollary~\ref{cor:power} hold for the induced graph on any
vertex subset with adjusted constants.
\end{corollary}

\begin{proof}
Take the bipartite double cover and select both copies of the
subset. A biclique projects injectively because a vertex common
to the two projected parts would give a loop. Each original edge
is used at most twice by the projected packing. Keeping one
biclique and removing all others sharing an edge with it therefore
costs at most $st+1$ copies at each step.
\end{proof}

In dimension four the gap is now between $q^6$ and $q^{27/4}$.
Can arbitrary vertex restrictions improve on the exponent available
with definable vertices? The argument here needs $q\Delta$ large,
both to dominate the spectral error and to discard closed exceptional
loci. For larger forbidden bicliques there is another limitation.
In the alternating case the degree bound $D_X\ge 2s-2$ and the
possibility of a transposition in the Frobenius coset guarantee
only $2s-4$ compatible marked columns. A longer walk in itself
does not provide more columns.

\paragraph{Finite checks.}
The accompanying \href{https://github.com/king-tero/definable-incidence-power-savings}{source package}
illustrates the support and convexity estimates, the spectral
argument and the tangent calculation. It also checks the $M_{23}$ and $M_{24}$
exchanges in explicit permutation models in dimensions five and six,
and the numerical exponents on a finite range. The proofs here are independent of these scripts and their
numerical cutoffs.

\paragraph{Use of AI.}
AI assisted in developing and checking the arguments, locating
references, preparing the finite checks and editing the manuscript.

\appendix
\section{Proof of the walk estimate}\label{sec:sqrt}

For dense graphs Alswek~\cite[Theorem~1]{Alswek} obtains a
square-root saving by passing to extension fields and counting
long walks. We use the argument of~\cite[Sections~3--6]{Alswek}
with two changes. First, the fixed power in~\eqref{eq:walk} will
give a small trace at a possibly much higher moment than the
fourth. We need bounds for the individual unsigned terms of this
trace. Second, Alswek uses univariate root tests and a rounding
argument to transfer cancellation to suitable extension degrees.
We use finite covers and a Galois stratification over the ultraproduct.
Neither argument requires a first-order predicate to keep its meaning
under field extension.

\subsection{Finding the cells}

Use the notation of Theorem~\ref{thm:walk}. Empty sets give a
vacuous assertion, and bounded field orders are covered by the
degree bounds with adjusted constants. Suppose the theorem fails uniformly.
For each positive integer $i$ choose an instance where \emph{every}
partition with at most $i$ cells, defining complexities at most $i$,
omitted set of size at most $iq^{d-1}$ and cell sizes between
$q^d/i$ and $iq^d$ has centred norm greater than $iq^{-1/2}$.
Here the complexity bound includes the omitted set. Necessarily
$q\to\infty$. Work in a nonprincipal ultraproduct $F$ of this
sequence. Any partition constructed below with fixed bounds will
meet all these allowances on a set in the ultrafilter.

In counting norms set $T=q^{-b/2}E$. Rescaling the two Hilbert
spaces in~\eqref{eq:operator} gives exactly this matrix, with
$H=T^*T$. The entries of $q^{lb}H^l$ count walks in a fixed
definable family. A multiplicity can be implemented by a bounded
extra index, encoded by a tuple of zeros and ones in any characteristic.
By~\eqref{eq:walk} the counts are $O(q^{lb-d})$.
If $lb<d$, they vanish for large $q$, so $T=0$. Otherwise uniform
definable counting gives
\[
            H^l(u,u')=q^{-d}\kappa(u,u')+O(q^{-d-1/2}),
\]
where $\kappa$ takes boundedly many bounded rational values with
definable level sets. This also covers $lb=d$, by testing the
bounded integer counts exactly.

For each level relation on $U\times U$, apply
\cite[Corollary~1.3]{PS}. Over every sufficiently large finite
field this gives bounded definable partitions of both copies
of $U$. On any pair $V,W$ of their cells, subtracting the actual
density on $V\times W$ leaves a kernel whose sum on every
subrectangle is $O(q^{-1/4}|V||W|)$. Take a common refinement of
all these partitions on the same set $U$. Remove cells of size $O(q^{d-1})$.
By definable counting the remaining cells $C_1,\ldots,C_c$
have sizes $\asymp q^d$. Write $U_*$ for their union. When it is
empty there is nothing to prove.

For a unit vector $f$ in counting norm supported on $U_*$ and
centred on all the cells, we have
\begin{equation}\label{eq:small}
                 \langle f,H^lf\rangle=o(1)
\end{equation}
uniformly in $f$. Indeed, from each level indicator subtract
the cell-pair averages for its \emph{own} partitions. The averages
give zero against $f\otimes\overline f$ by refinement. The remaining
bounded kernel has discrepancy $O(q^{2d-1/4})$ on arbitrary
rectangles by the cited corollary. To test it against $f$, truncate
at $R q^{-d/2}$ with $R>1$. Each discarded tail has $\ell^1$ norm
at most $q^{d/2}/R$, while $\|f\|_1\ll q^{d/2}$. After scaling
by $q^{-d}$ the terms involving a tail cost $O(1/R)$. Integrating
level sets of the real and imaginary parts of the truncated vector
bounds the remaining term by $O(R^2q^{-1/4})$. The pointwise
counting error contributes $O(q^{-1/2})$. Letting $R$ grow slowly
proves~\eqref{eq:small}.

Write $T_*$ for the restriction to the columns in $U_*$,
$H_*=T_*^*T_*$ and $P$ for the orthogonal projection off the
cell constants on $U_*$. By the spectral theorem and convexity,
\[
              \|Tf\|_2^{2l}\le\langle f,H^lf\rangle
\]
for the unit vectors above. Thus $\|T_*P\|=o(1)$. This step uses
zero extension to the original matrix $H$. We have not compared
signed quadratic forms by an entrywise inequality.

\subsection{The cost of signs}

Put $S=P H_* P$. Adding the cell average $I-P$ to the identity
gives $J=I+(I-P)$, which dominates $P$ in absolute value entry by
entry. The matrix $I-P$ has row and column sums one and entries
$O(q^{-d})$.
For any fixed $k\ge l$,
\begin{equation}\label{eq:absolute}
                    \operatorname{tr}((J H_* J)^k)=O_k(1).
\end{equation}
To see this, expand each $J$ as the sum of the identity and the
averaging matrix. Every word containing an averaging factor has
entries $O_k(q^{-d})$ by the bounded row and column sums of the
other factors. The one remaining word $H_*^k$ has the same bound
by~\eqref{eq:walk}, since its walks form a subset of the original
walks. Summing the diagonal proves~\eqref{eq:absolute}.

In particular $|S|\le J H_* J$ entrywise, whence
$\operatorname{tr}(S^l)\le\operatorname{tr}((J H_* J)^l)=O(1)$.
Fix $p=l+1$. Positivity of $S$ now gives
\begin{equation}\label{eq:signed}
     0\le\operatorname{tr}(S^p)
                \le\|T_*P\|^2\operatorname{tr}(S^{p-1})=o(1).
\end{equation}
The distinction between the last two displays is essential.
The second gives cancellation, while the first bounds the terms
before cancellation.

\subsection{Clearing the cell sizes}

We can fix the number $c$ and all formulas along our ultraproduct.
Let $n_i=|C_i|$, $\Lambda=\prod_i n_i\asymp q^{cd}$ and let $E_*$
be the unnormalised matrix on $U_*$. We have
\begin{equation}\label{eq:clear}
   \Lambda P=\Lambda I-
        \sum_{i=1}^c \left(\prod_{j\ne i} n_j\right)
                               1_{C_i}1_{C_i}^{\mathsf T}.
\end{equation}
Thus the entries of $\Lambda E_* P$ use only sums, products
and differences of definable indicators and counts. Extend the
matrix by zero to the ambient affine spaces of dimensions $u,v$.
In doing this, the diagonal $I$ on the right of~\eqref{eq:clear}
is the indicator of equality \emph{on $U_*$}.

We spell out how to make a matrix on each extension field. Apply
\cite[Lemma~3.1]{Definable} to every indicator used here, including
the positive level sets of the multiplicity. Each set is the image
on rational points of finitely many finite covers of locally closed
pieces. Both the membership test and the common bound on the number
of witnesses transfer by \L o\'s's theorem, simultaneously for all inputs.
Partition the sources into affine pieces and use equations for the
graphs of the maps, introducing an inverse variable for a principal
open. All systems now have bounded numbers of variables and bounded
degrees. These bounds need only be fixed on a set of factors in the ultrafilter. This suffices to contradict
an unbounded ratio along that sequence. On the base field the witness count $z$ for any indicator
vanishes off its set and lies between $1$ and a common fixed integer
$e_0$ on it. The integer polynomial
\[
                    e_0!-\prod_{i=1}^{e_0}(i-z)
\]
is $e_0!$ times the indicator there. It has zero constant term.
The counts and the polynomial are evaluated in characteristic zero.

Use these polynomials, clearing the fixed factorial denominators by
a common power $c_0$ of $e_0!$. On $\F_Q$, $Q=q^n$, evaluate the resulting
integer expressions with the same systems, and denote the resulting
matrix by $B_n$. Products of counts use independent witnesses.
Only the identity
\[
                         B_1=c_0\Lambda E_* P
\]
at degree one is required. In particular we never divide by cell
counts on extension fields.

Set $\beta=b+2cd$. For
\[
                  C_n=\operatorname{tr}((B_n^{\mathsf T}B_n)^p)
\]
we claim that $C_1=o(q^{\beta p})$ and that, when we expand
$C_n$ as a fixed integer combination of counts of affine systems,
each count at $n=1$ is separately $O(q^{\beta p})$.
The first assertion follows from~\eqref{eq:signed}. For the second,
each monomial replacing an indicator still requires at least one
witness, so on the base field its absolute contribution is bounded
by a constant times that indicator. After division by $\Lambda$
each term coming from~\eqref{eq:clear} is bounded by the corresponding
identity or cell-averaging term, up to a fixed factor. Hence each
expanded count, divided by $q^{bp}\Lambda^{2p}$, is bounded by a
constant times~\eqref{eq:absolute} with $k=p$. This proves both
claims without using cancellation to estimate an individual count.

\subsection{Transfer to the extension tower}

Stratify each of these finitely many systems over $\overline F$
into disjoint geometrically integral locally closed pieces permuted
by Galois. For instance, remove the intersections and singular loci
of the irreducible components of the reduction and repeat on the
complement. All strata are defined over one finite extension $F_h/F$.
Use the generator of its Galois group induced by the $q$-power maps
in the factors, as in~\cite[Section~3.1]{Definable}. The strata
specialise over $\F_{q^h}$ on a set in the ultrafilter. They still
partition all geometric points, by transfer over algebraically
closed fields. Frobenius permutes them as before, since raising a
point to the $q$th power carries its equations to their coefficient
conjugates. Each fixed piece descends to $F$ by Galois descent on
its closure and boundary. Its specialisation over $\F_q$ remains
geometrically integral of the same dimension and agrees with the
corresponding stratum over $\overline{\F_q}$.
A moved piece contains no rational point, by disjointness.

For each system the separate bound just proved rules out any
fixed piece of dimension greater than $\beta p$, by Lang--Weil.
If $a_\nu$ counts the fixed strata of dimension $\beta p$ for
system $\nu$ and $c_\nu$ is its integer coefficient, then
\[
             \sum_\nu c_\nu a_\nu
                  = q^{-\beta p} C_1+O(q^{-1/2})=o(1).
\]
The left side is constant on the set of factors retained, so it
is zero. Fix any one such base field. For $(n,h)=1$ exactly the
same strata are fixed by the $n$th power of Frobenius. Their
leading terms still cancel and Lang--Weil gives
$C_n=o(Q^{\beta p})$ as $n\to\infty$ through those degrees.
We do not need uniformity in the base field for this limit.

For each prime $p_0\mid h$ choose an irreducible polynomial of
degree $p_0$ over the base field. Its number of roots in $\F_Q$
is $p_0\,1_{p_0\mid n}$. Thus
\[
         G_n=\prod_{p_0\mid h,\ p_0\text{ prime}}
                        (p_0-p_0\,1_{p_0\mid n})
\]
is an integer combination of polynomial counts of bounded
complexity. It vanishes on the excluded degrees and $G_1\ge1$.
The real symmetric matrices
\[
        M_n=G_n\begin{pmatrix}0&B_n\\ B_n^{\mathsf T}&0\end{pmatrix},
             \qquad X_n=Q^{-\beta/2} M_n
\]
therefore satisfy
\begin{equation}\label{eq:tower}
        \operatorname{tr}(X_n^{2p})=2G_n^{2p}Q^{-\beta p}C_n
                    \longrightarrow0\qquad(n\to\infty)
\end{equation}
over all extension degrees. All normalising powers in this trace
are integral, even when $\beta$ is odd.

\subsection{Long walks}

We give the argument of~\cite[Section~6]{Alswek}, recalling its
two arithmetic inputs~\cite[Section~3, Facts A and B]{Alswek}.
We first fix the base field. For an integer combination $g_n(x)$
of counts of fibres of fixed polynomial systems over $\F_q$, and
any integer $w$, one has
\begin{equation}\label{eq:gap}
      \sum_x |g_n(x)|^2=o(Q^{w+1})
            \quad\Longrightarrow\quad
      \sum_x |g_n(x)|^2=O(Q^w).
\end{equation}
Here $x$ runs through the $\F_Q$-points of an affine space or a
fixed finite disjoint union of such spaces.

To recall why this applies to signed counts, take a prime
$\ell\ne\charac\F_q$ and an embedding of $\overline{\mathbb Q}_\ell$
into $\mathbb C$. For each projection $\pi$ to $x$, base change
for compactly supported cohomology and the Grothendieck trace
formula~\cite[(1.12.1)]{DeligneI} express the fibre count by the
alternating sum of traces on the stalks of
$R^i\pi_!\overline{\mathbb Q}_\ell$. Constructibility, mixedness
and the weight filtration~\cite[Theorems~3.3.1 and~3.4.1(ii)]{DeligneII}
give a finite stratification into smooth connected locally closed
strata on which $g_n$ is a virtual sum of traces of pure lisse
sheaves of integral weights. Trace is additive on a filtration.
On a stratum of dimension $d_0$ write the virtual trace as the
difference of two sums, repeating terms for integer coefficients.
This is precisely the input to \cite[Theorem~3.5]{Xu}, which allows
cancellation even within a weight. Take threshold $w-d_0$ and the
second moment. Either $|g_n(x)|\le C Q^{(w-d_0)/2}$ at every point
over every extension, where $C$ is the sum of the ranks on both
sides, or the sum of squares on the stratum divided by
$Q^{w+1}$ has limsup at least one. The hypothesis excludes the
second alternative by nonnegativity. Summing the first bound over
$O(Q^{d_0})$ points on each stratum proves~\eqref{eq:gap}.

The other input is a uniform bound for the length of an exponential
sum. For the zero set of polynomials of degrees at most $D\ge1$ in
$m'\ge1$ affine variables the point count over $\F_Q$ is a sum of
terms $\pm z^n$ of length at most $3(24D+12)^{m'}$. This follows
from the trace formula and the compactly supported Betti number
bound~\cite[Corollary~1.1.4]{WZ} for the common zero set
over the algebraic closure with $\ell$ invertible, independently
of the number of equations. A system with no variables contributes a constant zero
or one.

Write $h_0=u+v+1$ using the two ambient affine dimensions. For
the Frobenius norm put
\[
       D_j(n)=Q^{j-h_0}\|X_n^j\|_{\mathrm F}^2
             =Q^{-h_0-(\beta-1)j}\|M_n^j\|_{\mathrm F}^2 .
\]
Since $Q^u+Q^v\le Q^{h_0}$ we have $D_0(n)\le1$. For each fixed
$j$, boundedness of $D_j(n)$ as $n$ varies implies
\[
        Q^{-1}D_{j+1}(n)
         \le \|X_n\|_{\mathrm{op}}^2 D_j(n)
         \le \operatorname{tr}(X_n^{2p})^{1/p}D_j(n)=o(1)
\]
by~\eqref{eq:tower}. Each entry of $M_n^{j+1}$ is an integer
combination of polynomial fibre counts, obtained by summing a
walk with fixed endpoints over its internal vertices and witnesses.
Sum over the two endpoint blocks, diagonal for even $j+1$ and
off-diagonal for odd $j+1$. Thus~\eqref{eq:gap} with
$w=h_0+(\beta-1)(j+1)$ proves boundedness
of $D_{j+1}(n)$.

To remove the dependence on $j$ and the field, expand the two
walks in the square defining $D_j(n)$, with shared endpoints.
Each step has a bounded list of systems with bounded integer
coefficients, using new variables at that step. Both the number of
variables and the number of equations are $O(j)$. Degrees remain
bounded independently of $j$ because adjacent steps use shared
variables without polynomial substitution. The Betti bound therefore
expresses $D_j(n)$ as a signed sum of powers of length at most
$C_0^j$ for $j\ge1$, with $C_0$ uniform in the factors. Normalisation
merely rescales the bases.

Combine equal nonzero bases. Each surviving base has modulus at most
one. Indeed if there are $k>0$ bases then $k$ consecutive shifts
recover the individual terms by an invertible Vandermonde matrix,
and the sequence is bounded. Grouping terms cannot increase the sum
of absolute coefficients, so the triangle inequality gives
$D_j(n)\le C_0^j$, also when no base survives.

Finally take $n=1$. Symmetry gives
\[
       (q\|X_1\|_{\mathrm{op}}^2)^j
         \le q^j\|X_1^j\|_{\mathrm F}^2
         = q^{h_0} D_j(1)\le q^{h_0} C_0^j .
\]
Take $j$th roots and let $j\to\infty$ with the factor fixed.
Since $\|X_1\|_{\mathrm{op}}=G_1 c_0\Lambda q^{-cd}\|T_*P\|$
and $G_1 c_0\Lambda q^{-cd}\gg1$, we obtain~\eqref{eq:mixing}
uniformly on a set in the ultrafilter. This contradicts the
choice of the sequence and proves Theorem~\ref{thm:walk}.
\hfill$\square$

\phantomsection

\end{document}